\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Associative graph products: all open cases of Nowakowski and Rall except Vizing's conjecture}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\car}{\mathbin{\square}}
\newcommand{\str}{\mathbin{\boxtimes}}
\newcommand{\lex}{\mathbin{\bullet}}
\newcommand{\sym}{\mathbin{\nabla}}
\newcommand{\eqv}{\mathbin{\equiv}}
\newcommand{\dis}{\mathbin{\boxtimes^c}}
\newcommand{\coc}{\mathbin{\square^c}}
\newcommand{\cod}{\mathbin{\times^c}}
\newcommand{\ir}{\operatorname{ir}}
\newcommand{\IR}{\operatorname{IR}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\pn}{\operatorname{pn}}
\newcommand{\co}[1]{\overline{#1}}
\newcommand{\FF}{\mathcal F}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\RR}{\mathcal R}
\newcommand{\CC}{\mathcal C}
\newcommand{\file}[1]{\texttt{#1}}

\title[Associative graph products]{Associative graph products: all open cases of Nowakowski and Rall except Vizing's conjecture}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In 1996 Nowakowski and Rall asked for nine associative graph products and for parameters $p$ of independence, domination
and coloring whether $p(G\otimes H)\ge p(G)p(H)$ or $p(G\otimes H)\le p(G)p(H)$ holds for all graphs $G$ and $H$. Their
tables have 22 open entries, one of them Vizing's conjecture. Others have decided three. We decide the rest, except
Vizing's conjecture. Three true entries were expected to be false: the adomatic number is submultiplicative for the
direct, the Cartesian and the strong product. This follows from an upper bound for this number in terms of common
neighbors. Two conjectures on the chromatic number are true. For the complements they say that the clique cover number
satisfies $\theta(G\otimes H)\ge\theta(G)\theta(H)$ for the Cartesian and the direct product. For the direct product we
show that $\chi(G)^2\le|V(G)|\,\chi_f(G)$ for every graph $G$, where $\chi_f$ is the fractional chromatic number. Two
conjectures on the upper irredundance number and one on the achromatic number are true as well. Two others are false: one
on the lower irredundance number of Cartesian products, by factors with 14 and 8 vertices, and one on the achromatic number
of equivalence products, by factors with 31 and 33 vertices.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Nine products}

All graphs in this paper are finite and simple, and as in \cite{NR} they have at least two vertices. For vertices $a$ and $b$ of
a graph we write $a\sim b$ if they are adjacent, $a\simeq b$ if they are equal or adjacent, and $a\perp b$ if they are neither
equal nor adjacent. The complement of a graph $G$ is $\co G$.

A product of two graphs $G$ and $H$ is here a graph with the vertex set $V(G)\times V(H)$. Whether two different vertices
$(a,x)$ and $(b,y)$ are adjacent depends only on the relation of $a$ and $b$, which can be $\sim$, $=$ or $\perp$, and on the
relation of $x$ and $y$. There are $256$ rules of this kind. Imrich and Izbicki \cite{II} showed that $20$ of them are
associative and that $10$ of these depend on the edges of both factors. Table~\ref{tab:products} lists nine of the ten. The
tenth is the lexicographic product with the two factors exchanged. The last three products in the table are \emph{complementary}
products: $G\otimes^cH$ is the complement of $\co G\otimes\co H$, for $\otimes=\str,\car,\times$.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
product & & $(a,x)$ and $(b,y)$ are adjacent if and only if\\
\midrule
direct (categorical) & $G\times H$ & $a\sim b$ and $x\sim y$\\
Cartesian & $G\car H$ & ($a\sim b$ and $x=y$) or ($a=b$ and $x\sim y$)\\
strong & $G\str H$ & $a\simeq b$ and $x\simeq y$\\
lexicographic & $G\lex H$ & $a\sim b$, or ($a=b$ and $x\sim y$)\\
symmetric difference & $G\sym H$ & exactly one of $a\sim b$ and $x\sim y$ holds\\
equivalence & $G\eqv H$ & ($a\simeq b$ and $x\simeq y$) or ($a\perp b$ and $x\perp y$)\\
disjunction & $G\dis H$ & $a\sim b$ or $x\sim y$\\
co-Cartesian & $G\coc H$ & neither ($a=b$ and $x\perp y$) nor ($a\perp b$ and $x=y$)\\
co-direct & $G\cod H$ & not both $a\perp b$ and $x\perp y$\\
\bottomrule
\end{tabular}
\caption{The nine products. The vertices $(a,x)$ and $(b,y)$ are different.}
\label{tab:products}
\end{table}

Nowakowski and Rall \cite{NR} asked in 1996 how the parameters of independence, domination and coloring behave under these
products. Let $p$ be such a parameter. Is it true that
\begin{equation}\label{eq:question}
  p(G\otimes H)\ge p(G)\,p(H)\qquad\text{or that}\qquad p(G\otimes H)\le p(G)\,p(H)
\end{equation}
for all graphs $G$ and $H$? The best known case is Vizing's conjecture \cite{V}. It says that
$\gamma(G\car H)\ge\gamma(G)\gamma(H)$ for the domination number $\gamma$.

\subsection{The parameters}

The closed neighborhood $N[v]$ of a vertex $v$ is the set of all vertices $w\simeq v$. A set $D$ of vertices is
\emph{dominating} if it meets $N[v]$ for every vertex $v$. A \emph{private neighbor} of an element $d$ of $D$ is a vertex $w$
with $N[w]\cap D=\{d\}$, where $w=d$ is allowed. The set $D$ is \emph{irredundant} if each of its elements has a private
neighbor. A dominating set is minimal if and only if it is irredundant. Table~\ref{tab:parameters} contains the parameters that
we need. They satisfy
\begin{equation}\label{eq:chain}
  \ir(G)\le\gamma(G)\le i(G)\le\beta(G)\le\Gamma(G)\le\IR(G),
\end{equation}
see \cite{CHM}. A partition of $V(G)$ into nonempty independent sets such that every two of them are joined by an edge is called
a \emph{complete coloring} of $G$. The tables in \cite{NR} also have rows for the domatic number and the total domination
number, but no open entries there.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
$\chi(G)$ & least number of classes in a partition of $V(G)$ into independent sets\\
$\psi(G)$ & largest number of classes in a complete coloring of $G$ (achromatic number)\\
$i(G)$, $\beta(G)$ & smallest and largest size of a maximal independent set\\
$\gamma(G)$, $\Gamma(G)$ & smallest and largest size of a minimal dominating set\\
$\ir(G)$, $\IR(G)$ & smallest and largest size of a maximal irredundant set\\
$\ad(G)$ & least number of classes in a partition of $V(G)$ into dominating sets none of\\
 & which is the union of two disjoint dominating sets (adomatic number)\\
\bottomrule
\end{tabular}
\caption{The parameters.}
\label{tab:parameters}
\end{table}

\subsection{The open entries}

The answers to the questions \eqref{eq:question} are collected in two tables in \cite{NR}. There is a row for each parameter and
each of the two signs, and a column for each product. An entry is a plus if the inequality is true for all $G$ and $H$, a minus
if there is a counterexample, and a question mark if neither was known. There are $22$ question marks. We write $p\ge p^2$ and
$p\le p^2$ for the two inequalities, as in \cite{NR}.

Eleven of the open entries form a list of seven conjectures \cite[Section 2.4]{NR}. Nowakowski and Rall believed that the
following is true for all graphs $G$ and $H$, but could not prove it.
\begin{enumerate}
\item $\ir(G\car H)\ge\ir(G)\ir(H)$.
\item $i(G\times H)\ge i(G)i(H)$.
\item $\gamma(G\car H)\ge\gamma(G)\gamma(H)$ (Vizing's conjecture).
\item $\Gamma(G\times H)\ge\Gamma(G)\Gamma(H)$; \ $\Gamma(G\car H)\ge\Gamma(G)\Gamma(H)$.
\item $\IR(G\dis H)\le\IR(G)\IR(H)$; \ $\IR(G\cod H)\le\IR(G)\IR(H)$.
\item $\chi(G\coc H)\ge\chi(G)\chi(H)$; \ $\chi(G\cod H)\ge\chi(G)\chi(H)$.
\item $\psi(G\eqv H)\ge\psi(G)\psi(H)$; \ $\psi(G\cod H)\ge\psi(G)\psi(H)$.
\end{enumerate}
For the other eleven entries they expected counterexamples, but had not found any. These are $\Gamma\ge\Gamma^2$ for $\coc$ and
$\cod$, $\psi\le\psi^2$ for $\sym$ and $\dis$, $\ad\ge\ad^2$ for $\cod$, and $\ad\le\ad^2$ for $\times$, $\car$, $\str$, $\lex$,
$\sym$ and $\dis$.

\subsection{What was known}

Item 4 is true. Its second part was proved by Bre\v{s}ar \cite{B}, its first part by Bre\v{s}ar, Klav\v{z}ar and Rall
\cite{BKR}. Item 2 is false: Kuenzel and Rall \cite{KR} found graphs for which $i(G\times H)$ is even smaller than
$\min\{i(G),i(H)\}$. Vizing's conjecture is open, see the survey \cite{BDG}. Clark and Suen \cite{CS} proved
$\gamma(G\car H)\ge\frac12\gamma(G)\gamma(H)$, and a recent preprint of Aliabadi and Krop \cite{AK} has $\frac23$ in place of
$\frac12$. In 2022 item 1 was still unknown \cite[Section 6]{KR}. We have not found any other work on the remaining entries.

\subsection{Results}

\begin{theorem}\label{thm:main}
The inequalities in Table~\ref{tab:results} that are marked as true hold for all graphs $G$ and $H$, and there are
counterexamples to those that are marked as false.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{cllll}
\toprule
item & inequality & product & answer & proof\\
\midrule
1 & $\ir\ge\ir^2$ & $\car$ & false & Theorem~\ref{thm:ir}\\
2 & $i\ge i^2$ & $\times$ & false & \cite{KR}\\
3 & $\gamma\ge\gamma^2$ & $\car$ & open & (Vizing's conjecture)\\
4 & $\Gamma\ge\Gamma^2$ & $\times$, $\car$ & true & \cite{BKR}, \cite{B}\\
5 & $\IR\le\IR^2$ & $\dis$, $\cod$ & true & Theorems~\ref{thm:dis} and~\ref{thm:IRcod}\\
6 & $\chi\ge\chi^2$ & $\coc$, $\cod$ & true & Theorems~\ref{thm:clique} and~\ref{thm:chicod}\\
7 & $\psi\ge\psi^2$ & $\eqv$ & false & Corollary~\ref{cor:eqv}\\
 & & $\cod$ & true & Theorem~\ref{thm:psi}\\
\midrule
 & $\Gamma\ge\Gamma^2$ & $\coc$, $\cod$ & false & Proposition~\ref{prop:small}(a)\\
 & $\psi\le\psi^2$ & $\sym$, $\dis$ & false & Proposition~\ref{prop:small}(b)\\
 & $\ad\ge\ad^2$ & $\cod$ & false & Proposition~\ref{prop:small}(c)\\
 & $\ad\le\ad^2$ & $\lex$, $\sym$, $\dis$ & false & Proposition~\ref{prop:small}(d)\\
 & $\ad\le\ad^2$ & $\times$, $\car$, $\str$ & true & Theorem~\ref{thm:ad}\\
\bottomrule
\end{tabular}
\caption{The $22$ open entries of 1996. The first column is the number in the list of conjectures.}
\label{tab:results}
\end{table}

So ten entries are true, eleven are false, and only Vizing's conjecture remains open. The two entries for $\Gamma$ in the lower
half of the table follow already from Theorems 3.6 and 3.11 of \cite{NR}. The last line is a surprise, since counterexamples
were expected there. Three of the tools may be of interest without the tables.

The first one is an upper bound for the adomatic number. If a graph $P$ has $k$ vertices with at most $k$ common closed
neighbors, then $\ad(P)\le k$ (Theorem~\ref{thm:thin}). The case $k=2$ contains a theorem of Zelinka \cite{Z}, and it gives
$\ad(G\car H)\le2$ for all $G$ and $H$.

The second one concerns the clique cover number $\theta(A)$ of a graph $A$, the least number of cliques that cover $V(A)$. Since
$\theta(A)=\chi(\co A)$, item 6 says that
\begin{equation}\label{eq:theta}
  \theta(A\car B)\ge\theta(A)\,\theta(B)\qquad\text{and}\qquad\theta(A\times B)\ge\theta(A)\,\theta(B)
\end{equation}
for all graphs $A$ and $B$. We have $\gamma(A)\le\theta(A)$, and the first inequality is a companion of Vizing's conjecture. It
follows from the double count that Clark and Suen used for their theorem, and nothing is lost in this case
(Section~\ref{sec:coc}).

The third one is the inequality $\chi(G)^2\le|V(G)|\,\chi_f(G)$ for the fractional chromatic number (Lemma~\ref{lem:root}). We
need it for the second part of \eqref{eq:theta}. We have not found this inequality, or \eqref{eq:theta}, or
Theorem~\ref{thm:thin} in the literature.

Item 1 fails for two small graphs. Remove two disjoint edges from $K_7$ and add a leaf at every vertex. This graph has $\ir=7$.
The $4$-cycle with a leaf at every vertex has $\ir=4$. But their Cartesian product has a maximal irredundant set with $26$
vertices. We also give examples in which $\ir(G\car H)/(\ir(G)\ir(H))$ is arbitrarily close to $\frac23$ (Section~\ref{sec:ir}).

The first half of item 7 fails, too, but only for larger graphs. By a computation there is no counterexample in which both
factors have at most $5$ vertices. We construct a graph $G$ with $47$ vertices, $\psi(G)\ge44$ and $\psi(G\eqv G)\le1935<44^2$,
and a pair of graphs with $31$ and $33$ vertices. The difference $\psi(G)\psi(H)-\psi(G\eqv H)$ can be arbitrarily large
(Section~\ref{sec:eqv}).

Sections~\ref{sec:ad} to~\ref{sec:small} can be read independently of each other, except that Section~\ref{sec:small} uses some
statements of Section~\ref{sec:ad}. Section~\ref{sec:programs} describes two programs that check the statements for small
graphs. The proofs do not use them.

\section{The adomatic number and thin sets}\label{sec:ad}

\subsection{An upper bound}

A dominating set is called \emph{indivisible} \cite{Z} if it is not the union of two disjoint dominating sets. So $\ad(P)$ is
the least number of classes in a partition of $V(P)$ into indivisible dominating sets. Such partitions exist: we can start with
the single class $V(P)$ and split classes as long as possible. The adomatic number was introduced by Cockayne and Hedetniemi
\cite{CH}.

\begin{lemma}\label{lem:one}
We have $\ad(P)=1$ if and only if $P$ has an isolated vertex.
\end{lemma}

\begin{proof}
The equation $\ad(P)=1$ means that $V(P)$ is indivisible. An isolated vertex belongs to every dominating set, so if there is
one, then $V(P)$ is indivisible. Now suppose that $P$ has no isolated vertex, and let $D$ be a minimal dominating set. Every
$d\in D$ has a private neighbor $w$. If $w\ne d$, then $w\notin D$, and if $w=d$, then no neighbor of $d$ is in $D$. In both
cases $d$ has a neighbor outside $D$. So $V(P)\setminus D$ is a dominating set, too, and $V(P)$ is not indivisible.
\end{proof}

\begin{theorem}\label{thm:thin}
Let $z_1,\dots,z_k$ be vertices of a graph $P$, not necessarily different. If at most $k$ vertices of $P$ lie in all of the sets
$N[z_1],\dots,N[z_k]$, then $\ad(P)\le k$.
\end{theorem}

\begin{proof}
We call a set $D$ of vertices \emph{thin} if there is a vertex $z$ with $|D\cap N[z]|\le1$. Subsets of thin sets are thin. If a
dominating set $D$ is thin, then it is indivisible, because only one of two disjoint subsets of $D$ can meet $N[z]$. So it is
enough to find a partition of $V(P)$ into at most $k$ thin dominating sets.

There is a partition of $V(P)$ into at most $k$ thin sets. To see this, let $q_1,\dots,q_r$ be the vertices that lie in all sets
$N[z_i]$, so that $r\le k$. Let $D_i=(V(P)\setminus N[z_i])\cup\{q_i\}$ for $i\le r$ and $D_i=V(P)\setminus N[z_i]$ for
$r<i\le k$. These sets are thin. They cover $V(P)$, because every vertex except $q_1,\dots,q_r$ is outside some $N[z_i]$. Now
keep each vertex in only one of the sets that contain it, and omit empty sets.

Consider all partitions of $V(P)$ into nonempty thin sets that have the least possible number of classes. This number is at most
$k$. Among these partitions choose one with the least number of edges inside the classes. We claim that all its classes are
dominating. Suppose that a class $D$ does not meet $N[v]$. Then $v$ lies in another class $E$.

If $v$ has no neighbor in $E$, then $(D\cup E)\cap N[v]=\{v\}$. So $D\cup E$ is thin, and if we replace $D$ and $E$ by
$D\cup E$, we get a partition into fewer thin sets, a contradiction.

If $v$ has a neighbor in $E$, we move $v$ from $E$ to $D$. The set $D\cup\{v\}$ is thin, because it meets $N[v]$ only in $v$.
The set $E\setminus\{v\}$ is thin and not empty. The number of classes is the same as before. But there are fewer edges inside
the classes, since $v$ has a neighbor in $E$ and none in $D$. This is a contradiction, too.
\end{proof}

\begin{corollary}\label{cor:thin}
\begin{enumerate}
\item[(a)] (Zelinka \cite{Z}) If a graph $P$ has no isolated vertex and is disconnected or has diameter at least $3$, then
$\ad(P)=2$.
\item[(b)] We have $\ad(P)\le\gamma(\co P)$ for every graph $P$.
\item[(c)] We have $\ad(G\car H)=1$ if $G$ and $H$ both have an isolated vertex, and $\ad(G\car H)=2$ otherwise.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Two vertices in different components, or at distance at least $3$, have no common closed neighbor. So $\ad(P)\le2$, and the
rest is Lemma~\ref{lem:one}.

(b) Let $z_1,\dots,z_k$ be the elements of a dominating set of $\co P$ with $k=\gamma(\co P)$. Suppose that $w$ is not one of
them, but lies in all sets $N[z_i]$. Then $w$ is adjacent to all $z_i$ in $P$ and to none of them in $\co P$, a contradiction.
So at most $k$ vertices lie in all sets $N[z_i]$.

(c) Take $a\ne b$ in $V(G)$ and $x\ne y$ in $V(H)$. A vertex in $N[(a,x)]\cap N[(b,y)]$ differs from $(a,x)$ in at most one
coordinate, and also from $(b,y)$. So it is $(a,y)$ or $(b,x)$, and Theorem~\ref{thm:thin} with $k=2$ gives $\ad(G\car H)\le2$.
A vertex $(a,x)$ is isolated in $G\car H$ if and only if $a$ and $x$ are isolated. So the claim follows from
Lemma~\ref{lem:one}.
\end{proof}

\subsection{Products}

The following lemma is an exercise of Lov\'asz \cite[Problem 13.33]{Lbook} on hypergraphs, applied to the sets $A\cap N[v]$.

\begin{lemma}\label{lem:pair}
Let $A$ be an indivisible dominating set of a graph $G$. Then there are vertices $a$ and $a'$ of $G$, possibly equal, such that
exactly one element of $A$ lies in $N[a]\cap N[a']$.
\end{lemma}

\begin{proof}
The sets $A_v=A\cap N[v]$ are not empty. If one of them has only one element, let $a=a'=v$. Now let all of them have at least
two elements, and suppose that $|A_v\cap A_w|\ne1$ for all $v$ and $w$. We color the elements of $A$ red or blue, one after the
other, such that at no time a set $A_v$ has all its elements colored with the same color. Suppose that this fails for the
element $q$. Then red is forbidden by a set $A_v$ that contains $q$ and otherwise only red elements, and blue is forbidden by a
set $A_w$ that contains $q$ and otherwise only blue elements. So $A_v\cap A_w=\{q\}$, a contradiction. Hence the coloring
exists. In the end every $A_v$ has red and blue elements. So $A$ is the union of two disjoint dominating sets, which is not
possible.
\end{proof}

\begin{theorem}\label{thm:ad}
Let $\otimes$ be the direct, the Cartesian or the strong product. Then $\ad(G\otimes H)\le\ad(G)\ad(H)$ for all graphs $G$ and
$H$.
\end{theorem}

\begin{proof}
For the Cartesian product this follows from Corollary~\ref{cor:thin}(c) and Lemma~\ref{lem:one}. So let $\otimes$ be the direct
or the strong product, and let $P=G\otimes H$. Then the closed neighborhood of a vertex $(a,x)$ of $P$ is contained in
$N[a]\times N[x]$. Let $m=\ad(G)$ and $n=\ad(H)$.

Let $m,n\ge2$. Let $A_1,\dots,A_m$ be a partition of $V(G)$ into indivisible dominating sets. For each $i$ we choose vertices
$a_i,a_i'$ for $A_i$ as in Lemma~\ref{lem:pair}. A vertex that lies in the closed neighborhoods of all these $2m$ vertices
belongs to one of the sets $A_i$, and it is the only one of its kind in $A_i$. So there are at most $m$ such vertices. In the
same way there is a list of $2n$ vertices of $H$ with at most $n$ common closed neighbors. We have $mn\ge2m$ and $mn\ge2n$. So
we can choose $mn$ vertices $z_1,\dots,z_{mn}$ of $P$ such that every vertex of the first list is the first coordinate of some
$z_j$ and every vertex of the second list is the second coordinate of some $z_j$. The vertices in all sets $N[z_j]$ have one of
at most $m$ first coordinates and one of at most $n$ second coordinates. So there are at most $mn$ of them, and
Theorem~\ref{thm:thin} gives $\ad(P)\le mn$.

Let $m=1$ or $n=1$. By symmetry we can assume that $m=1$. Then $G$ has an isolated vertex $g$ by Lemma~\ref{lem:one}. In the
direct product the vertices $(g,x)$ are isolated, and $\ad(P)=1$. Let $\otimes$ be the strong product. If $H$ has an isolated
vertex $h$, then $(g,h)$ is isolated and $\ad(P)=1$. If not, then $n\ge2$. The vertices $(g,x)$ with $x\in V(H)$ are not joined
to the other vertices of $P$, so $P$ is not connected. Two vertices in different components have no common closed neighbor, and
Theorem~\ref{thm:thin} gives $\ad(P)\le2\le n$.
\end{proof}

The three products behave differently. For the Cartesian product the adomatic number is at most $2$. For the strong product
Theorem~\ref{thm:ad} is sharp, because $K_m\str K_n=K_{mn}$ and $\ad(K_n)=n$. For the direct product there is a bound that is
linear in the smaller one of the two numbers, and it has the right order of magnitude.

\begin{proposition}\label{prop:direct}
For all graphs $G$ and $H$ we have
\begin{equation}\label{eq:three}
  \ad(G\times H)\le3\min\{\ad(G),\ad(H)\}.
\end{equation}
On the other hand, $\ad(K_n)=n$ and $\ad(K_n\times K_n)\ge n/5$ for all $n\ge2$.
\end{proposition}

\begin{proof}
Let $m=\ad(G)$. If $m=1$, then $\ad(G\times H)=1$ as above. Let $m\ge2$, let $Q$ be the set of the at most $m$ common closed
neighbors of the $2m$ vertices $a_i,a_i'$ from the last proof, and let $S$ consist of these vertices and of the elements of $Q$.
So $|S|\le3m$. No vertex of $G$ is adjacent to all elements of $S$, because it would belong to $Q$ and so to $S$, but no vertex
is adjacent to itself. In particular $|S|\ge2$, since $G$ has no isolated vertex. Take a vertex $x$ of $H$. The vertices $(c,x)$
of $G\times H$ with $c\in S$ are pairwise nonadjacent, and they have no common neighbor. So they have no common closed neighbor,
and Theorem~\ref{thm:thin} gives $\ad(G\times H)\le|S|\le3m$. By symmetry this proves \eqref{eq:three}.

In $K_n$ every single vertex is a dominating set, so $\ad(K_n)=n$. In $K_n\times K_n$ a vertex that is not dominated by $(a,x)$
has the first coordinate $a$ or the second coordinate $x$. So three vertices with three different first and three different
second coordinates form a dominating set. Hence an indivisible dominating set does not contain six vertices with different first
and different second coordinates. By K\"onig's theorem it is contained in the union of five rows and columns, so it has at most
$5n$ elements. A partition of the $n^2$ vertices into such sets has at least $n/5$ classes.
\end{proof}

\section{Clique covers and the co-Cartesian product}\label{sec:coc}

Let $\theta(A)$ be the clique cover number of a graph $A$, the least number of cliques whose union is $V(A)$. Then
$\chi(G)=\theta(\co G)$. Since the complement of $G\coc H$ is $\co G\car\co H$, the two statements of the following theorem are
equivalent.

\begin{theorem}\label{thm:clique}
We have $\theta(A\car B)\ge\theta(A)\,\theta(B)$ for all graphs $A$ and $B$. Equivalently, $\chi(G\coc H)\ge\chi(G)\,\chi(H)$
for all graphs $G$ and $H$.
\end{theorem}

A clique of $A\car B$ lies in one row $\{a\}\times V(B)$ or in one column $V(A)\times\{x\}$. We forget the graphs and prove a
statement on covers of a grid. If $\FF$ is a family of subsets of a finite set $V$ with union $V$, let $\rho(\FF)$ be the least
number of members of $\FF$ with union $V$.

\begin{theorem}\label{thm:grid}
Let $V$ and $W$ be finite sets, $\FF$ a family of subsets of $V$ with union $V$, and $\QQ$ a family of subsets of $W$ with union
$W$. Suppose that $V\times W$ is the union of $N$ sets, each of the form $\{a\}\times Q$ with $a\in V$, $Q\in\QQ$ or of the form
$F\times\{x\}$ with $F\in\FF$, $x\in W$. Then $N\ge\rho(\FF)\,\rho(\QQ)$.
\end{theorem}

\begin{proof}
We call the sets of the first form row sets and the other ones column sets. For $x\in W$ let $t_x$ be the number of column sets
$F\times\{x\}$, and let $N_x$ be the set of all $a\in V$ for which $(a,x)$ lies in a row set. Let $p=\rho(\FF)$, and let
$F_1,\dots,F_p$ be members of $\FF$ with union $V$. We choose a partition of $V$ into sets $Z_1,\dots,Z_p$ with
$Z_i\subseteq F_i$.

For $x\in W$ let $j_x$ be the number of all $i$ with $Z_i\cap N_x=\emptyset$. The sets $F_i$ for the other $p-j_x$ indices cover
$N_x$, and the sets $F$ of the column sets at $x$ cover $V\setminus N_x$. So $p\le(p-j_x)+t_x$, that is, $j_x\le t_x$.

Now fix $i$, and let $r_i$ be the number of row sets $\{a\}\times Q$ with $a\in Z_i$. If $Z_i\cap N_x\ne\emptyset$, then $x$
belongs to the set $Q$ of one of these row sets. For every other $x$ we take a member of $\QQ$ that contains $x$. In this way we
cover $W$, so
\[
  \rho(\QQ)\le r_i+\bigl|\{x\in W:Z_i\cap N_x=\emptyset\}\bigr|.
\]
We sum over $i=1,\dots,p$. Every row set is counted in exactly one $r_i$. So
\[
  \rho(\FF)\,\rho(\QQ)\le\sum_{i=1}^pr_i+\sum_{x\in W}j_x\le\sum_{i=1}^pr_i+\sum_{x\in W}t_x=N.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clique}]
Let $K$ be a clique of $A\car B$. Every two of its vertices differ in exactly one coordinate. If $K$ contains two vertices
$(a,x)$ and $(a,y)$ of one row, then every other vertex $(b,z)$ of $K$ is in this row, too, because $b\ne a$ would imply $z=x$
and $z=y$. If $K$ does not contain two vertices of one row, then all its vertices have the same second coordinate. So
$K=\{a\}\times Q$ with a clique $Q$ of $B$, or $K=F\times\{x\}$ with a clique $F$ of $A$. Theorem~\ref{thm:grid} for the
families of all cliques of $A$ and of $B$ gives $\theta(A\car B)\ge\theta(A)\,\theta(B)$.
\end{proof}

\begin{remark}
The proof of Theorem~\ref{thm:grid} is the double count of Clark and Suen \cite{CS}. The closed neighborhood of $(a,x)$ in
$A\car B$ is the union of $\{a\}\times N[x]$ and $N[a]\times\{x\}$. So a dominating set $D$ gives a cover of $V(A)\times V(B)$
with $2|D|$ sets, and Theorem~\ref{thm:grid} gives $2\gamma(A\car B)\ge\gamma(A)\gamma(B)$, which is their theorem. A clique
lies in a row or in a column, and therefore the factor $2$ does not occur in Theorem~\ref{thm:clique}. We always have
$\gamma\le\theta$. For graphs $A$ with $\gamma(A)=\theta(A)$ Vizing's conjecture was proved by Barcalkin and German \cite{BG},
see \cite[Section 2]{BDG}.
\end{remark}

\section{The co-direct product and the fractional chromatic number}\label{sec:cod}

In $G\cod H$ two different vertices $(a,x)$ and $(b,y)$ are nonadjacent if and only if $a\perp b$ and $x\perp y$.

A \emph{weighting} of a graph $G$ is a function $f:V(G)\to[0,\infty)$ such that $f(I)=\sum_{v\in I}f(v)\le1$ for every
independent set $I$. The fractional chromatic number $\chi_f(G)$ is the largest total weight $f(V(G))$ of a weighting. (Usually
it is defined by fractional colorings. By the duality theorem of linear programming this is the same number.) Let $n=|V(G)|$,
and let $\beta(G)$ be the independence number. Then
\begin{equation}\label{eq:chif}
  \frac n{\beta(G)}\le\chi_f(G)\le n,\qquad\chi_f(G')\le\chi_f(G)\quad\text{for every induced subgraph $G'$ of $G$.}
\end{equation}
The first inequality follows from the constant weighting $1/\beta(G)$, the second one from $f(v)\le1$. For the third one we
extend a weighting of $G'$ by $0$.

\begin{lemma}\label{lem:root}
We have $\chi(G)^2\le|V(G)|\,\chi_f(G)$ for every graph $G$.
\end{lemma}

\begin{proof}
Here we also allow a graph with one vertex, for which the claim is true. We use induction on $n=|V(G)|$. Let $c=\chi_f(G)$ and
$\beta=\beta(G)$.

\emph{The case $\beta\ge4$.} Let $I$ be an independent set with $\beta$ elements. If $I=V(G)$, then $\chi(G)=1$ and $nc\ge1$.
Otherwise the induction hypothesis for $G-I$ and \eqref{eq:chif} give $\chi(G)\le1+\chi(G-I)\le1+\sqrt{(n-\beta)c}$. Since
$c\ge n/\beta$, we have
\[
  \sqrt{nc}-\sqrt{(n-\beta)c}=\frac{\beta\sqrt c}{\sqrt n+\sqrt{n-\beta}}\ge\frac{\beta\sqrt c}{2\sqrt n}\ge\frac{\sqrt\beta}2\ge1 ,
\]
and so $\chi(G)\le\sqrt{nc}$.

\emph{The case $\beta\le3$.} We show that
\begin{equation}\label{eq:third}
  \chi(G)\le\frac{n+2c}3 .
\end{equation}
This is enough. Let $u=c/n$. By \eqref{eq:chif} we have $\frac13\le u\le1$. So $(4u-1)(u-1)\le0$, which is the same as
$(1+2u)^2\le9u$. Hence \eqref{eq:third} gives $\chi(G)^2\le n^2(1+2u)^2/9\le n^2u=nc$.

To prove \eqref{eq:third}, take as many pairwise disjoint independent sets with three elements as possible. Let $t$ be their
number, and let $G'$ be the graph induced by the other $n'=n-3t$ vertices. If $n'=0$, then $\chi(G)\le t=n/3$. Let $n'>0$. The
independent sets of $G'$ are the single vertices and the pairs of nonadjacent vertices. Let $M$ be a largest set of pairwise
disjoint pairs of nonadjacent vertices of $G'$. Let $\nu=|M|$, and let $U$ be the set of the vertices of $G'$ that are in no
pair of $M$. We use one color for each pair in $M$ and one for each vertex in $U$, so $\chi(G')\le n'-\nu$.

We now define a weighting of $G'$. The vertices in $U$ are pairwise adjacent, because $M$ is as large as possible. Let $\{u,v\}$
be a pair in $M$. There are no two different vertices $w,w'$ in $U$ with $u\perp w$ and $v\perp w'$, since otherwise we could
replace the pair $\{u,v\}$ by the pairs $\{u,w\}$ and $\{v,w'\}$. So there are two types of pairs.
\begin{enumerate}
\item[(i)] One vertex of the pair, say $u$, is adjacent to all vertices in $U$. Then $u$ gets the weight $\frac12$, and $v$ gets
the weight $0$.
\item[(ii)] There is exactly one $w\in U$ with $u\perp w$, and it is also the only one with $v\perp w$. Then $u$ and $v$ both
get the weight $\frac12$. We call $w$ marked.
\end{enumerate}
The marked vertices in $U$ get the weight $\frac12$ and the other vertices in $U$ the weight $1$. This is a weighting: two
nonadjacent vertices from pairs in $M$ have together at most the weight $1$. Two nonadjacent vertices, one from $U$ and one from
a pair in $M$, have together at most the weight $1+0$ if the pair is of type (i), and $\frac12+\frac12$ if it is of type (ii).

Compared with the weight $1$ for every vertex, a pair of type (i) loses $\frac32$. A pair of type (ii) loses $1$, and its marked
vertex loses $\frac12$. So the total weight is at least $n'-\frac32\nu$, and $\chi_f(G')\ge n'-\frac32\nu$. Together with
\eqref{eq:chif} we get
\[
  \chi(G')\le n'-\nu=\tfrac13\bigl(n'+2(n'-\tfrac32\nu)\bigr)\le\tfrac13\bigl(n'+2\chi_f(G')\bigr)\le\tfrac13(n'+2c),
\]
and $\chi(G)\le t+\chi(G')\le t+\frac13(n-3t+2c)=\frac13(n+2c)$.
\end{proof}

By \eqref{eq:chif} the lemma implies $\chi(G)\le\sqrt{\beta(G)}\,\chi_f(G)$. For graphs with a small independence number this is
better than the bound $\chi(G)\le(1+\ln\beta(G))\,\chi_f(G)$ of Lov\'asz \cite{Lratio}.

\begin{theorem}\label{thm:chicod}
For all graphs $G$ and $H$ we have
\[
  \chi(G\cod H)\ge\max\bigl\{|V(H)|\,\chi_f(G),\ |V(G)|\,\chi_f(H)\bigr\}\ge\chi(G)\,\chi(H).
\]
\end{theorem}

\begin{proof}
Let $f$ be a weighting of $G$ with total weight $\chi_f(G)$. We give the vertex $(a,x)$ of $G\cod H$ the weight $f(a)$. Let $I$
be an independent set of $G\cod H$. The first coordinates of its elements are pairwise different and nonadjacent. So they form
an independent set of $G$, and the weight of $I$ is at most $1$. Hence the number of colors in a proper coloring of $G\cod H$ is
at least the total weight, which is $|V(H)|\,\chi_f(G)$. By symmetry it is at least $|V(G)|\,\chi_f(H)$. The larger one of these
two numbers is at least the square root of their product. By Lemma~\ref{lem:root} this root is
\[
  \sqrt{|V(G)|\,\chi_f(G)}\,\sqrt{|V(H)|\,\chi_f(H)}\ge\chi(G)\,\chi(H).\qedhere
\]
\end{proof}

For $A=\co G$ and $B=\co H$ this is the second part of \eqref{eq:theta}, because the complement of $G\cod H$ is
$\co G\times\co H$.

\section{The achromatic number of the co-direct product}\label{sec:psi}

The second half of item 7 is true. The following lemma says that we need not use all vertices.

\begin{lemma}\label{lem:extend}
If a graph has $t$ pairwise disjoint nonempty independent sets, every two of them joined by an edge, then its achromatic number
is at least $t$.
\end{lemma}

\begin{proof}
We add the other vertices one after the other. If the next vertex has a neighbor in each of the present sets, it forms a new
set. Otherwise we put it into a set in which it has no neighbor. All sets stay independent, and every two are still joined by an
edge.
\end{proof}

\begin{theorem}\label{thm:psi}
We have $\psi(G\cod H)\ge\psi(G)\,\psi(H)$ for all graphs $G$ and $H$.
\end{theorem}

\begin{proof}
Let $A_1,\dots,A_p$ and $X_1,\dots,X_q$ be complete colorings of $G$ and of $H$ with $p=\psi(G)$ and $q=\psi(H)$. We define two
families of independent sets of $P=G\cod H$.

Let $|A_i|\le|X_j|$, and write $A_i=\{a_0,\dots,a_{r-1}\}$ and $X_j=\{x_0,\dots,x_{s-1}\}$. For $l=0,\dots,s-1$ let $K_l$ be the
set of the $r$ vertices $(a_u,x_{u+l})$ with $0\le u<r$, where the index $u+l$ is taken modulo $s$. These $s$ sets form a
partition of $A_i\times X_j$. Since $r\le s$, any two elements of $K_l$ have different first and different second coordinates.
These are nonadjacent, because $A_i$ and $X_j$ are independent. So $K_l$ is independent in $P$. It contains one vertex $(a,x)$
for every $a\in A_i$. Let $\RR$ be the family of all sets $K_l$, for all pairs $(i,j)$ with $|A_i|\le|X_j|$.

Every two sets $K,K'$ in $\RR$ are joined by an edge. Let $K\subseteq A_i\times X_j$ and $K'\subseteq A_{i'}\times X_{j'}$. If
$i=i'$, then for $a\in A_i$ there are vertices $(a,x)\in K$ and $(a,y)\in K'$. They are different, because $K$ and $K'$ are
disjoint, and so they are adjacent. If $i\ne i'$, there is an edge of $G$ that joins some $a\in A_i$ to some $b\in A_{i'}$. For
the vertices $(a,x)\in K$ and $(b,y)\in K'$ we have $a\sim b$, so they are adjacent.

Let $\CC$ be the family that we get in the same way with the two factors exchanged, for all pairs $(i,j)$ with $|X_j|\le|A_i|$.
Every such pair gives $|A_i|$ sets. If $|A_i|<|X_j|$, the pair $(i,j)$ gives $|X_j|\ge2$ sets in $\RR$. If $|A_i|>|X_j|$, it
gives $|A_i|\ge2$ sets in $\CC$. If $|A_i|=|X_j|$, it gives at least one set in $\RR$ and one in $\CC$. So $|\RR|+|\CC|\ge2pq$,
and one of the families has at least $pq$ members. Now use Lemma~\ref{lem:extend}.
\end{proof}

\section{The achromatic number of the equivalence product}\label{sec:eqv}

The first half of item 7 is false. By Table~\ref{tab:products} two different vertices $(a,x)$ and $(b,y)$ of $G\eqv H$ are
adjacent if and only if the statements $a\simeq b$ and $x\simeq y$ are both true or both false. The idea of the counterexample
is this. The product contains a large clique, and its vertices are in different classes of a complete coloring. All other
classes have to be joined to these. An independent set that has edges to all vertices of the clique needs vertices of certain
kinds, and there are only few of them. If a class has no edge to some vertices of the clique, then the classes of these vertices
need additional vertices, and these are missing elsewhere.

\subsection{The graphs}

Let $p\ge2$, $k\ge1$ and $\mu\ge1$. We say that a graph $G$ is of the kind $(p,k,\mu)$ if it has the following form.
\begin{itemize}
\item There are $2p$ vertices $a_i^e$ with $1\le i\le p$ and $e\in\{0,1\}$. The vertices $a_i^e$ and $a_n^g$ are adjacent if and
only if $i\ne n$ and $e\ne g$. Let $A_i=\{a_i^0,a_i^1\}$, and let $A$ be the union of $A_1,\dots,A_p$.
\item There is a clique $S_0$ with $2k$ vertices. Every $b\in S_0$ has a type $\sigma=(\sigma_1,\dots,\sigma_p)\in\{0,1\}^p$,
and $b$ is adjacent to $a_i^e$ if and only if $e=\sigma_i$. Each of the $2^p$ types occurs at least $\mu$ times, and for every
$i$ exactly $k$ vertices in $S_0$ have $\sigma_i=0$.
\item There is one more vertex $b_0$, which is adjacent to all others.
\end{itemize}
For example, if every type occurs exactly $m$ times, then $G$ is of the kind $(p,2^{p-1}m,m)$. The left part of
Figure~\ref{fig:eqv} shows the case $p=3$. The set $S=S_0\cup\{b_0\}$ is a clique with $s=2k+1$ vertices, and $G$ has $s+2p$
vertices. Every vertex in $S$ has a neighbor in each $A_i$, and $a_i^0\sim a_n^1$ for $i\ne n$. So the sets $\{b\}$ with
$b\in S$ and the sets $A_1,\dots,A_p$ form a complete coloring, and
\begin{equation}\label{eq:psiG}
  \psi(G)\ge s+p .
\end{equation}
Moreover,
\begin{equation}\label{eq:one}
  \text{if $v\ne b_0$, then for every $i$ exactly one of $v\simeq a_i^0$ and $v\simeq a_i^1$ is true.}
\end{equation}
For $v\in S_0$ and for $v=a_n^g$ with $n\ne i$ this is the definition, and for $v\in A_i$ it holds because $a_i^0\perp a_i^1$.
For $v=b_0$ both are true.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  % left: the 6-cycle A for p = 3, its three opposite pairs, the clique S and one vertex b of type (0,0,1)
  \draw (0:1.25) -- (60:1.25) -- (120:1.25) -- (180:1.25) -- (240:1.25) -- (300:1.25) -- cycle;
  \draw[dashed] (0:1.25) -- (180:1.25);
  \draw[dashed] (60:1.25) -- (240:1.25);
  \draw[dashed] (120:1.25) -- (300:1.25);
  \draw (3.6,0) -- (0:1.25);
  \draw (3.6,0) -- (60:1.25);
  \draw (3.6,0) -- (300:1.25);
  \draw[black!55] (3.95,0) ellipse (0.75 and 1.45);
  \foreach \ang in {0,60,120,180,240,300} {\fill (\ang:1.25) circle (0.07);}
  \foreach \hx/\hy in {3.6/0, 3.95/0.95, 4.2/0.35, 4.25/-0.4, 3.95/-0.95} {\fill (\hx,\hy) circle (0.07);}
  \node[above] at (60:1.25) {\small $a_1^0$};
  \node[above] at (120:1.25) {\small $a_2^1$};
  \node[left] at (180:1.25) {\small $a_3^0$};
  \node[below] at (240:1.25) {\small $a_1^1$};
  \node[below] at (300:1.25) {\small $a_2^0$};
  \node at (1.62,-0.27) {\small $a_3^1$};
  \node[below] at (3.62,-0.05) {\small $b$};
  \node[above] at (3.95,0.98) {\small $b_0$};
  \node at (4.95,0) {\small $S$};
  % right: the vertices of the product, rows b_0, S_0, A and columns y_0, T_0, X, with their weights
  \fill[black!12] (6.6,-0.5) rectangle (9,1.6);
  \foreach \hx in {6.6,7.3,9,10.4} {\draw (\hx,-1.6) -- (\hx,1.6);}
  \foreach \hy in {-1.6,-0.5,1,1.6} {\draw (6.6,\hy) -- (10.4,\hy);}
  \node[above] at (6.95,1.6) {\small $y_0$};
  \node[above] at (8.15,1.6) {\small $T_0$};
  \node[above] at (9.7,1.6) {\small $X$};
  \node[left] at (6.6,1.3) {\small $b_0$};
  \node[left] at (6.6,0.25) {\small $S_0$};
  \node[left] at (6.6,-1.05) {\small $A$};
  \node at (8.15,0.25) {clique};
  \node at (9.7,1.3) {$1$};
  \node at (9.7,0.25) {$\frac12$};
  \node at (6.95,-1.05) {$1$};
  \node at (8.15,-1.05) {$\frac12$};
  \node at (9.7,-1.05) {$0$};
\end{tikzpicture}
\caption{Left: the graph $G$ for $p=3$. The vertices in $A$ form a $6$-cycle, and the dashed lines show the pairs $A_1,A_2,A_3$.
The vertex $b$ in $S_0$ has the type $(0,0,1)$. The other edges at $S$ are not drawn. Right: the vertices of $G\eqv H$. The set
$(S_0\cup\{b_0\})\times(T_0\cup\{y_0\})$ is a clique. The numbers are the weights of the other vertices.}
\label{fig:eqv}
\end{figure}

From now on let $G$ be of the kind $(p,k,\mu)$ and $H$ of the kind $(q,l,\nu)$. For $H$ we write $x_j^f$, $X_j$, $X$, $\tau$,
$T_0$, $y_0$, $T$ and $t=2l+1$ in place of $a_i^e$, $A_i$, $A$, $\sigma$, $S_0$, $b_0$, $S$ and $s$. Let $P=G\eqv H$.

\subsection{The weights}

The set $S\times T$ is a clique of $P$. Let $Q$ be the set of all other vertices of $P$. It is the union of $S\times X$,
$A\times T$ and $A\times X$, so $|Q|=2sq+2tp+4pq$. The vertices in $\{b_0\}\times X$ and in $A\times\{y_0\}$ get the weight $1$,
those in $S_0\times X$ and in $A\times T_0$ the weight $\frac12$, and those in $A\times X$ the weight $0$. The weight $w(C)$ of
a set $C\subseteq Q$ is the sum of the weights of its elements. In particular,
\begin{equation}\label{eq:wQ}
  w(Q)=2q+2p+2kq+2lp=sq+tp+p+q .
\end{equation}
Let $D(C)$ be the number of vertices in $S\times T$ that have no neighbor in $C$.

\begin{lemma}\label{lem:light}
\begin{enumerate}
\item[(a)] We have $D(\{u\})\ge\min\{sl,tk\}$ for every $u\in Q$.
\item[(b)] Let $C\subseteq Q$ be independent with $|C|\ge2$ and $w(C)<1$. Then $D(C)\ge\min\{\mu\nu,k,l\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u=(b,x)$ with $b\in S$ and $x\in X$. A vertex $(b',y)$ in $S\times T$ is not adjacent to $u$ if and only if $y\perp x$,
because $b\simeq b'$. There are $l$ such $y$ in $T$, so $D(\{u\})=sl$. In the same way $D(\{u\})=tk$ for $u\in A\times T$. Let
$u=(a,x)$ with $a\in A$ and $x\in X$. A vertex $(b,y)$ in $S\times T$ is not adjacent to $u$ if and only if exactly one of
$b\sim a$ and $y\sim x$ is true. Since $a$ has $k+1$ neighbors in $S$ and $x$ has $l+1$ neighbors in $T$, we get
$D(\{u\})=(k+1)l+k(l+1)=sl+k$.

(b) Whether a vertex $(b,y)$ in $S_0\times T_0$ has a neighbor in $C$ depends only on the type $\sigma$ of $b$ and the type
$\tau$ of $y$. If there is no neighbor for some pair $(\sigma,\tau)$, then $D(C)\ge\mu\nu$. So we assume that every vertex in
$S_0\times T_0$ has a neighbor in $C$.

We calculate modulo $2$. A vertex $(b,y)$ with the types $\sigma$ and $\tau$ is not adjacent
\begin{itemize}
\item to $(a_i^e,x_j^f)$ if and only if $\sigma_i+\tau_j=e+f+1$, because exactly one of $\sigma_i=e$ and $\tau_j=f$ has to be
true,
\item to $(b',x_j^f)$ with $b'\in S$ if and only if $\tau_j=f+1$,
\item to $(a_i^e,y')$ with $y'\in T$ if and only if $\sigma_i=e+1$.
\end{itemize}
So $(b,y)$ has no neighbor in $C$ if and only if $\sigma$ and $\tau$ solve a system of linear equations over the field with two
elements, with one equation for each element of $C$. By assumption this system has no solution. We draw it as a multigraph $M$
with the vertices $0,\sigma_1,\dots,\sigma_p,\tau_1,\dots,\tau_q$. An equation $\sigma_i+\tau_j=c$ gives an edge between
$\sigma_i$ and $\tau_j$ with the label $c$, and an equation $\sigma_i=c$ or $\tau_j=c$ gives an edge between $0$ and $\sigma_i$
or $\tau_j$ with the label $c$. Suppose that in every cycle of $M$ the sum of the labels is $0$, where two parallel edges are
also a cycle. Then we can solve the system. We give the value $0$ to the vertex $0$ and to one vertex in each of the other
components, and find the other values along a spanning forest. Every other edge closes a cycle with edges of the forest, so its
equation holds, too. We conclude that $M$ has a cycle $Z$ whose labels have the sum $1$.

Since $w(C)<1$, at most one element of $C$ is not in $A\times X$. So the vertex $0$ has at most one edge in $M$, and it is not
on $Z$. Hence $Z$ runs through $\sigma_{i_1},\tau_{j_1},\sigma_{i_2},\tau_{j_2},\dots,\sigma_{i_r},\tau_{j_r}$ and back to
$\sigma_{i_1}$, where $i_1,\dots,i_r$ are different and $j_1,\dots,j_r$ are different.

Let $r\ge2$. At every vertex $\tau_j$ on $Z$ there are two edges of $Z$. They come from two elements $(a_i^e,x_j^f)$ and
$(a_n^g,x_j^h)$ of $C$ with $i\ne n$. These are not adjacent, so exactly one of $a_i^e\simeq a_n^g$ and $x_j^f\simeq x_j^h$ is
true. The first one means $e\ne g$ and the second one $f=h$. So $e+g=f+h$, and the labels $e+f+1$ and $g+h+1$ of the two edges
are equal. The edges of $Z$ consist of $r$ such pairs, one for each $\tau_j$ on $Z$. So the sum of the labels is $0$, a
contradiction.

Let $r=1$. Then $C$ contains two elements $(a_i^e,x_j^f)$ and $(a_i^g,x_j^h)$ with $e+f\ne g+h$. So either $e=g$ and $f\ne h$,
or $e\ne g$ and $f=h$, and $C$ contains $\{a\}\times X_j$ with $a\in A$ or $A_i\times\{x\}$ with $x\in X$. By symmetry we can
assume the first case. Suppose that $C$ has another element $(v,z)$. It is adjacent neither to $(a,x_j^0)$ nor to $(a,x_j^1)$.
So the statements $z\simeq x_j^0$ and $z\simeq x_j^1$ are both false if $v\simeq a$, and both true if not. By \eqref{eq:one} for
$H$ this gives $z=y_0$. Since $(v,z)\in Q$, we have $v\in A$, and $(v,z)$ has the weight $1$, a contradiction. So
$C=\{a\}\times X_j$. Now let $b$ be one of the $k$ vertices in $S_0$ with $b\perp a$. Since $y_0$ is adjacent to both elements
of $X_j$, the vertex $(b,y_0)$ has no neighbor in $C$. So $D(C)\ge k$. In the other case we get $D(C)\ge l$.
\end{proof}

\subsection{The upper bound}

\begin{theorem}\label{thm:eqv}
Let $p,q\ge2$, let $G$ be of the kind $(p,k,\mu)$ and $H$ of the kind $(q,l,\nu)$, and let $d=\min\{\mu\nu,k,l\}$. If $d>2pq$,
then
\[
  \psi(G\eqv H)\le(s+p)(t+q)-\min\bigl\{pq-p-q,\ \tfrac12d-pq\bigr\},
\]
where $s=2k+1$ and $t=2l+1$. By \eqref{eq:psiG} we have $(s+p)(t+q)\le\psi(G)\,\psi(H)$.
\end{theorem}

\begin{proof}
Take a complete coloring of $P$ with $\psi(P)$ classes. The $st$ vertices of the clique $S\times T$ are in different classes.
Let $C_1,\dots,C_N$ be the other classes. They are subsets of $Q$, and $\psi(P)=st+N$. Let $Y$ be the set of all vertices in $Q$
that are in the first $st$ classes. We claim that
\begin{equation}\label{eq:Y}
  |Y|\ge D(C_i)\qquad\text{for }i=1,\dots,N.
\end{equation}
Let $(b,y)\in S\times T$ have no neighbor in $C_i$. The class of $(b,y)$ is joined to $C_i$ by an edge, so it contains a vertex
besides $(b,y)$, and this vertex is in $Q$. Different vertices of $S\times T$ are in different classes. This proves
\eqref{eq:Y}.

If all classes $C_i$ have at least the weight $1$, then \eqref{eq:wQ} gives $N\le w(Q)=sq+tp+p+q$, and so
$\psi(P)\le(s+p)(t+q)-(pq-p-q)$.

Now suppose that some class $C_i$ has a smaller weight. None of the classes $C_1,\dots,C_N$ consists of only one vertex.
Otherwise \eqref{eq:Y} and Lemma~\ref{lem:light}(a) would give $|Q|\ge|Y|\ge\min\{sl,tk\}$, but we show below that this is
false. So all of them have at least two elements, and \eqref{eq:Y} and Lemma~\ref{lem:light}(b) give $|Y|\ge d$. Hence
$N\le\frac12(|Q|-d)=sq+tp+2pq-\frac12d$, and $\psi(P)\le(s+p)(t+q)-(\frac12d-pq)$.

It remains to show that $\min\{sl,tk\}>|Q|$. By symmetry it is enough to look at $sl$. We have $k,l\ge2pq+1$, so
$s-4p\ge4p(q-1)+3$ and $l-2q\ge2q(p-1)+1$. With $t=2l+1$ we get
\[
  sl-|Q|=(s-4p)(l-2q)-12pq-2p\ge\bigl(4p(q-1)+3\bigr)\bigl(2q(p-1)+1\bigr)-12pq-2p .
\]
Since $(p-1)(q-1)\ge1$, $q-1\ge\frac q2$ and $p-1\ge\frac p2$, the product on the right side is at least $8pq+2pq+3pq+3$. So
$sl-|Q|\ge pq-2p+3>0$.
\end{proof}

\begin{corollary}\label{cor:eqv}
Let $G$ be the graph with $p=3$ in which each of the eight types occurs exactly five times. It has $47$ vertices,
$\psi(G)\ge44$, and $\psi(G\eqv G)\le1935<44^2$.
\end{corollary}

\begin{proof}
The graph is of the kind $(3,20,5)$. So $s=41$ and $d=20>18$, and Theorem~\ref{thm:eqv} gives
$\psi(G\eqv G)\le44^2-\min\{3,1\}$. In numbers: the clique $S\times S$ has $1681$ vertices, $|Q|=528$ and $w(Q)=252$. A class of
$Q$ with only one vertex would need $|Y|\ge820$. So there are at most $252$ classes in $Q$, or there is one of weight less than
$1$, $|Y|\ge20$, and there are at most $\frac12(528-20)=254$ classes.
\end{proof}

\begin{remark}\label{rem:eqv}
Fewer vertices suffice. Let $G$ be the graph with $p=2$ in which the types $(0,0)$ and $(1,1)$ occur seven times and the other
two types six times, and let $H$ be the graph with $p=3$ in which the types $(0,0,0)$ and $(1,1,1)$ occur four times and the
other six types three times. They are of the kinds $(2,13,6)$ and $(3,13,3)$ and have $31$ and $33$ vertices. Here $s=t=27$ and
$d=13>12$, so $\psi(G\eqv H)\le29\cdot30-\frac12$. Hence $\psi(G\eqv H)\le869$, but $\psi(G)\,\psi(H)\ge870$.

The difference is not bounded. If $p=q$ and every type occurs $m$ times in $G$ and in $H$, then $d=\min\{m^2,2^{p-1}m\}$. For
large $m$ Theorem~\ref{thm:eqv} gives $\psi(G)\,\psi(H)-\psi(G\eqv H)\ge p^2-2p$.
\end{remark}

\section{Upper irredundance of the co-direct product}\label{sec:IRcod}

\begin{theorem}\label{thm:IRcod}
We have $\IR(G\cod H)\le\IR(G)+\IR(H)$ for all graphs $G$ and $H$. If $G$ or $H$ is complete, then $\IR(G\cod H)=1$. In all
cases $\IR(G\cod H)\le\IR(G)\,\IR(H)$.
\end{theorem}

\begin{proof}
Let $D=\{(a_1,x_1),\dots,(a_k,x_k)\}$ be an irredundant set of $G\cod H$ with $k$ elements, and let $(b_i,y_i)$ be a private
neighbor of $(a_i,x_i)$. For $j\ne i$ the vertex $(b_i,y_i)$ is neither equal nor adjacent to $(a_j,x_j)$, so $b_i\perp a_j$ and
$y_i\perp x_j$. But it is equal or adjacent to $(a_i,x_i)$, so $b_i\simeq a_i$ or $y_i\simeq x_i$. Let $I$ be the set of all $i$
with $b_i\simeq a_i$. For $i\in I$ the vertex $b_i$ lies in $N[a_i]$, but not in $N[a_j]$ for any $j\ne i$. So the vertices
$a_i$ with $i\in I$ are different and form an irredundant set of $G$. Hence $|I|\le\IR(G)$. In the same way the vertices $x_i$
with $i\notin I$ form an irredundant set of $H$. So $k\le\IR(G)+\IR(H)$.

If $G$ or $H$ is complete, then so is $G\cod H$, and $\IR(G\cod H)=1$. If neither is complete, then $\IR(G)$ and $\IR(H)$ are at
least $2$, because two nonadjacent vertices form an irredundant set. So $\IR(G)+\IR(H)\le\IR(G)\,\IR(H)$.
\end{proof}

Both bounds are attained. Let $G$ consist of two triangles $a_1a_2a_3$ and $b_1b_2b_3$ and of the edges $a_1b_1$ and $a_2b_2$.
In $G\cod G$ the set $\{(a_1,a_3),(a_2,a_3),(a_3,a_1),(a_3,a_2)\}$ is irredundant. Private neighbors are $(b_1,b_3)$,
$(b_2,b_3)$, $(b_3,b_1)$ and $(b_3,b_2)$. But $\IR(G)=2$. To see this, let $D$ be an irredundant set with two elements in one
triangle, say in the first one. Their private neighbors are in the second triangle, so the two elements are $a_1$ and $a_2$,
with the private neighbors $b_1$ and $b_2$. Then no vertex of the second triangle is in $D$. The vertex $a_3$ is not in $D$
either, because it would have no private neighbor. So $D$ has only these two elements.

\section{Upper irredundance of the disjunction}\label{sec:dis}

In $G\dis H$ two vertices $(a,x)$ and $(b,y)$ are adjacent if and only if $a\sim b$ or $x\sim y$.

\begin{theorem}\label{thm:dis}
We have $\IR(G\dis H)\le\IR(G)\,\IR(H)$ for all graphs $G$ and $H$.
\end{theorem}

For the proof let $D=\{d_1,\dots,d_k\}$ be an irredundant set of $G\dis H$ with $k$ elements, $d_i=(a_i,x_i)$. Let
$A=\{a_1,\dots,a_k\}$ and $X=\{x_1,\dots,x_k\}$. We write $g=\IR(G)$ and $h=\IR(H)$ and have to show that $k\le gh$. We write
$a\not\sim b$ if $a$ and $b$ are not adjacent. They can be equal then.

\subsection{Three kinds of indices}

Let $I_0$ be the set of all $i$ for which $d_i$ has no neighbor in $D$. If $i\notin I_0$, then $d_i$ is not its own private
neighbor. So it has a private neighbor $p_i=(b_i,y_i)$ with $p_i\sim d_i$, that is, with $b_i\sim a_i$ or $y_i\sim x_i$. Let
$I_1$ be the set of all $i\notin I_0$ for which there is such a $p_i$ with $b_i\sim a_i$. In this case we choose $p_i$ in this
way. Let $I_2$ be the set of all other indices. For $i\in I_2$ we have $y_i\sim x_i$ and $b_i\not\sim a_i$.

Let $i\notin I_0$ and $j\ne i$. Since $p_i$ is not in $N[d_j]$, we have
\begin{equation}\label{eq:priv}
  b_i\not\sim a_j,\qquad y_i\not\sim x_j,\qquad p_i\ne d_j\qquad\text{for all $j\ne i$.}
\end{equation}
This has the following consequences.
\begin{align}
  &\text{If $i\in I_1$, then $a_j\ne a_i$ for all $j\ne i$. If $i\in I_2$, then $x_j\ne x_i$ for all $j\ne i$.}\label{eq:diff}\\
  &\text{If $i\in I_2$, then $b_i$ is adjacent to no element of $A$.}\label{eq:noA}\\
  &\text{If $i\in I_0$, then $a_i$ is adjacent to no element of $A$, and $x_i$ to no element of $X$.}\label{eq:iso}
\end{align}
Let $A_0$ and $X_0$ be the sets of all $a_i$ and of all $x_i$ with $i\in I_0$, and let $\alpha=|A_0|$ and $\xi=|X_0|$. Then
$|I_0|\le\alpha\xi$. Let $A_1$ be the set of all $a_i$ with $i\in I_1$, and $X_2$ the set of all $x_i$ with $i\in I_2$. By
\eqref{eq:diff} we have $|A_1|=|I_1|$ and $|X_2|=|I_2|$, and $A_1\cap A_0=X_2\cap X_0=\emptyset$.

\subsection{Pairs}

Call an index $i\in I_1$ \emph{bad} if $b_i\in A_1$. Then $b_i=a_j$ for exactly one $j\in I_1$, and $j\ne i$. By \eqref{eq:priv}
the vertex $a_i$ is the only neighbor of $a_j=b_i$ in $A$. If $j$ is bad, too, then $b_j$ is a neighbor of $a_j$ in $A$, so
$b_j=a_i$. We join every bad $i$ to its $j$. Then $i$ determines $j$, and $j$ determines $i$, and by the last remark the sets
$\{i,j\}$ are pairwise disjoint. Let $w$ be their number. In each of these pairs we fix an order $(i,j)$ with $b_i=a_j$, and we
call $i$ the first and $j$ the second index. Let $M$ be the set of the $w$ vertices $a_j$ for the second indices $j$. The
$q=|I_1|-2w$ indices in $I_1$ that are in no pair are called single. If $t\in I_1$ is single, then $b_t\notin A_1$. We note that
\begin{equation}\label{eq:M}
  \begin{gathered}
  \text{the vertices in $M$ are pairwise nonadjacent, each of them has a neighbor in $A$,}\\
  \text{and each of them is $b_i$ for some $i\in I_1$.}
  \end{gathered}
\end{equation}

In the same way we call $l\in I_2$ bad if $y_l\in X_2$. This gives $w'$ disjoint pairs $(l,m)$ of indices in $I_2$ with
$y_l=x_m$, the set $M'$ of the $w'$ vertices $x_m$ for the second indices $m$, and $q'=|I_2|-2w'$ single indices $t$, for which
$y_t\notin X_2$. The analog of \eqref{eq:M} holds for $M'$, $X$ and the vertices $y_l$ with $l\in I_2$. Altogether
\begin{equation}\label{eq:k}
  k\le\alpha\xi+(2w+q)+(2w'+q').
\end{equation}

\subsection{Irredundant sets in the factors}

\begin{lemma}\label{lem:bounds}
\begin{enumerate}
\item[(G1)] $g\ge\alpha+w+q$.
\item[(H1)] $h\ge\xi+w'+q'$.
\item[(G2)] If $w'\ge1$, then $g\ge w+2$.
\item[(H2)] If $w\ge1$, then $h\ge w'+2$.
\item[(G3)] If $I_2\ne\emptyset$ and $q\le1$, then $g\ge w+q+1$.
\item[(H3)] If $I_1\ne\emptyset$ and $q'\le1$, then $h\ge w'+q'+1$, except possibly if $w=0$ and $q=q'=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(G1) We show that $S=A_0\cup(A_1\setminus M)$ is irredundant. It has $\alpha+(2w+q)-w$ elements. A vertex in $A_0$ is adjacent
to no vertex in $A$, so it is its own private neighbor. Let $(i,j)$ be a pair. The vertex $b_i=a_j\in M$ is not in $S$, and
$a_i$ is its only neighbor in $A$. So it is a private neighbor of $a_i$. Let $t\in I_1$ be single. Then $a_t$ is the only
neighbor of $b_t$ in $A$. The vertex $b_t$ is not in $A_1$. It is not in $A_0$ either, because it has a neighbor in $A$. So it
is a private neighbor of $a_t$.

(H1) In the same way $X_0\cup(X_2\setminus M')$ is irredundant.

For the other parts we use that independent sets are irredundant.

(G2) Let $(l,m)$ be a pair in $I_2$. We show that $M\cup\{a_m,b_l\}$ is an independent set with $w+2$ elements. We have
$p_l=(b_l,x_m)$ and $d_m=(a_m,x_m)$. So \eqref{eq:priv} gives $b_l\ne a_m$ and $b_l\not\sim a_m$. The vertex $a_m$ is not in $M$
by \eqref{eq:diff}, and it is adjacent to no vertex in $M$ by \eqref{eq:M} and \eqref{eq:priv}. By \eqref{eq:noA} the vertex
$b_l$ has no neighbor in $A$. So it has no neighbor in $M$, and it is not in $M$ by \eqref{eq:M}.

(H2) Let $(i,j)$ be a pair in $I_1$. We show that $M'\cup\{x_j,y_i\}$ is an independent set with $w'+2$ elements. We have
$p_i=(a_j,y_i)$ and $d_j=(a_j,x_j)$. So \eqref{eq:priv} gives $y_i\ne x_j$ and $y_i\not\sim x_j$. The vertex $x_j$ is not in
$M'$ by \eqref{eq:diff}, and by \eqref{eq:priv} it is not adjacent to the vertices $y_l$ with $l\in I_2$, which include those in
$M'$. Also by \eqref{eq:priv} the vertex $y_i$ is not adjacent to any $x_m$ with $m\in I_2$. So it has no neighbor in $M'$, and
it is not in $M'$, because every vertex in $M'$ is adjacent to some $x_l$ with $l\in I_2$.

(G3) Let $l\in I_2$. As in (G2) for $a_m$, the vertex $a_l$ is not in $M$ and has no neighbor in $M$. So $M\cup\{a_l\}$ is
independent, which is the claim for $q=0$. Let $q=1$, and let $t$ be the single index in $I_1$. The vertices $a_t$, $b_t$ and
$b_l$ have no neighbor in $M$ either: for $a_t$ and $b_t$ this follows from \eqref{eq:M} and \eqref{eq:priv}, for $b_l$ from
\eqref{eq:noA}. They are not in $M$, because $t$ is single, and $b_l$ has no neighbor in $A$. If $a_l\ne b_t$, then
$a_l\perp b_t$ by \eqref{eq:priv}, and $M\cup\{a_l,b_t\}$ is independent with $w+2$ elements. Let $a_l=b_t$. Then $a_t\sim a_l$.
By \eqref{eq:noA} the vertex $b_l$ is adjacent neither to $a_t$ nor to $a_l$, so in particular $b_l\ne a_t$. Hence
$M\cup\{a_t,b_l\}$ is independent with $w+2$ elements.

(H3) Let $i\in I_1$. By \eqref{eq:diff} the vertex $x_i$ is not in $X_2$, and by \eqref{eq:priv} it is not adjacent to any $y_l$
with $l\in I_2$. So $M'\cup\{x_i\}$ is independent, which is the claim for $q'=0$. Let $q'=1$, and let $t$ be the single index
in $I_2$. If $w\ge1$, the claim is (H2). So let $w=0$. We have to find an independent set with $w'+2$ elements if $q\ge2$. The
vertices $x_i$, $y_i$, $x_t$ and $y_t$ are not in $M'$ and have no neighbor in $M'$. For $x_i$ we have just seen this, for $y_i$
see (H2). The vertices $x_t$ and $y_t$ are not in $M'$, because $t$ is single, and they have no neighbor in $M'$ by
\eqref{eq:priv}. If $x_i\ne y_t$, then $x_i\perp y_t$ by \eqref{eq:priv}, and we can take $M'\cup\{x_i,y_t\}$. If $y_i\ne x_t$,
then $y_i\perp x_t$ by \eqref{eq:priv}, and we can take $M'\cup\{y_i,x_t\}$. If neither is the case for any $i\in I_1$, then
$x_i=y_t$ and $y_i=x_t$ for all $i\in I_1$. For two different $i,j\in I_1$ this gives $y_i=x_t\sim y_t=x_j$, which contradicts
\eqref{eq:priv}. So $|I_1|=1$, and since $w=0$, we have $q=1$.
\end{proof}

\subsection{The count}

\begin{proof}[Proof of Theorem~\ref{thm:dis}]
\emph{Case A: $I_0\ne\emptyset$.} Let $u=\alpha+q$ and $u'=\xi+q'$. Both are at least $1$. Let $U=u$ if $w'=0$ and
$U=\max\{u,2\}$ if $w'\ge1$. Let $U'=u'$ if $w=0$ and $U'=\max\{u',2\}$ if $w\ge1$. By (G1), (G2), (H1) and (H2) we have
$g\ge w+U$ and $h\ge w'+U'$. So
\[
  gh\ge wU'+w'U+UU'\ge2w+2w'+uu'.
\]
Since $\alpha,\xi\ge1$, we have $uu'=(\alpha+q)(\xi+q')\ge\alpha\xi+q+q'$. Now \eqref{eq:k} gives $gh\ge k$.

\emph{Case B: $I_0=\emptyset$.} Then $k=s+r$ with $s=|I_1|=2w+q$ and $r=|I_2|=2w'+q'$.

If $r=0$, then $k=2w+q$, and $g\ge w+q$ by (G1). For $w=0$ this is enough. For $w\ge1$ we have $h\ge2$ by (H2), and
$gh\ge2w+2q\ge k$. The case $s=0$ is the same with (H1) and (G2).

Let $s,r\ge1$. We put $S=\lceil s/2\rceil$ and $R=\lceil r/2\rceil$. Then $g\ge S+1$. For $q\le1$ this is (G3), since $S=w+q$.
For $q\ge2$ it follows from (G1), since $S=w+\lceil q/2\rceil\le w+q-1$. In the same way (H3) and (H1) give $h\ge R+1$, except
possibly if $w=0$ and $q=q'=1$. If $h\ge R+1$, then
\[
  gh\ge(S+1)(R+1)=2S+2R+(S-1)(R-1)\ge s+r=k .
\]
In the exceptional case we have $s=1$ and $r=2w'+1$. Then $g\ge2$ by (G3) and $h\ge w'+1$ by (H1), and $gh\ge2w'+2=k$.
\end{proof}

\section{Lower irredundance of Cartesian products}\label{sec:ir}

\subsection{Maximal irredundant sets}

Let $D$ be a set of vertices of a graph. The elements of $N[v]\cap D$ are the \emph{dominators} of the vertex $v$. A vertex
without dominators is called \emph{undominated}. Let $\pn(d)$ be the set of the private neighbors of $d\in D$, that is, of the
vertices whose only dominator is $d$. We say that a vertex $v\notin D$ \emph{kills} $d\in D$ if $\pn(d)\subseteq N[v]$.

\begin{lemma}\label{lem:kill}
Let $D$ be an irredundant set. Then $D$ is a maximal irredundant set if and only if every vertex $v\notin D$ for which $N[v]$
contains an undominated vertex kills some element of $D$.
\end{lemma}

\begin{proof}
Subsets of irredundant sets are irredundant. So $D$ is maximal if and only if $D\cup\{v\}$ is not irredundant for all
$v\notin D$. In the set $D\cup\{v\}$ the private neighbors of $v$ are the undominated vertices in $N[v]$, and the private
neighbors of $d\in D$ are the elements of $\pn(d)\setminus N[v]$.
\end{proof}

The \emph{corona} of a graph $A$ is the graph that we get if we add to every vertex $v$ of $A$ a new vertex $v'$, its leaf,
which is joined to $v$ only.

\begin{lemma}\label{lem:corona}
Let $G$ be the corona of a graph with $n$ vertices. Then every maximal irredundant set of $G$ has exactly $n$ elements. So all
six numbers in \eqref{eq:chain} are equal to $n$.
\end{lemma}

\begin{proof}
Let $D$ be a maximal irredundant set of $G$. If $D$ contains $v$ and its leaf $v'$, then $v'$ has no private neighbor, because
$N[v']=\{v,v'\}\subseteq N[v]$. So $D$ contains at most one of them.

Suppose that $D$ contains neither $v$ nor $v'$. Then $v'$ is undominated. By Lemma~\ref{lem:kill} it kills some $d\in D$, so
$\pn(d)\subseteq\{v,v'\}$. Since $v'$ is undominated, $\pn(d)=\{v\}$. So $d$ is a neighbor of $v$ different from $v'$, and it is
not a leaf. Its leaf $d'$ is not a private neighbor of $d$, although $d'\in N[d]$. So $d'$ has another dominator than $d$. This
can only be $d'$ itself. But $D$ does not contain both $d$ and $d'$, a contradiction. So $D$ contains exactly one vertex of each
of the $n$ sets $\{v,v'\}$.
\end{proof}

\subsection{Cells}

Let $G$ and $H$ be the coronas of two graphs $A$ and $B$. For $a\in V(A)$ and $b\in V(B)$ we write
\[
  X(a,b)=(a,b),\quad R(a,b)=(a,b'),\quad C(a,b)=(a',b),\quad K(a,b)=(a',b').
\]
These four vertices of $G\car H$ form the \emph{cell} $(a,b)$ in the row $a$ and the column $b$. They form a $4$-cycle with the
edges $XR$, $RK$, $KC$ and $CX$. The other edges of $G\car H$ are
\begin{itemize}
\item $X(a,b)X(c,b)$ and $R(a,b)R(c,b)$ for every edge $ac$ of $A$ and every $b$,
\item $X(a,b)X(a,e)$ and $C(a,b)C(a,e)$ for every edge $be$ of $B$ and every $a$.
\end{itemize}
So $K(a,b)$ has only the neighbors $R(a,b)$ and $C(a,b)$. Outside its cell $R(a,b)$ is joined only to vertices $R$ in the same
column, and $C(a,b)$ only to vertices $C$ in the same row. We describe a set $D$ of vertices by a table that shows for every
cell the letters of its vertices in $D$.

\subsection{The counterexample}

Let $A$ be the graph with the vertices $p,q,r,y,z,s,t$ in which all pairs are adjacent except $p,z$ and $q,y$. So $A$ is $K_7$
without two disjoint edges. Let $B$ be the $4$-cycle with the vertices $0,1,2,3$ in this order.

\begin{theorem}\label{thm:ir}
Let $G$ and $H$ be the coronas of $A$ and $B$. They are connected and have $14$ and $8$ vertices, $\ir(G)=7$ and $\ir(H)=4$, but
$\ir(G\car H)\le26<28$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92]
  % four columns of cells, a cell is 0.8 wide and 0.5 high; X lower left, R lower right, C upper left, K upper right
  \foreach \row/\lab in {6/p, 5/q, 4/r, 3/y, 2/z, 1/s, 0/t} {
    \node at (-0.65,\row+0.25) {$\lab$};
    \foreach \col in {0,2,4,6} {
      \draw[black!55] (\col,\row) rectangle (\col+0.8,\row+0.5);
      \draw[fill=white] (\col,\row) circle (0.07);
      \draw[fill=white] (\col+0.8,\row) circle (0.07);
      \draw[fill=white] (\col,\row+0.5) circle (0.07);
      \draw[fill=white] (\col+0.8,\row+0.5) circle (0.07);
    }
  }
  \foreach \col/\lab in {0/0, 2/1, 4/2, 6/3} {\node at (\col+0.4,7.1) {$\lab$};}
  % the 26 elements of D
  \foreach \hx/\hy in {0.8/6, 0/6.5, 4/6.5, 2.8/5, 2/5.5, 6/5.5, 4.8/4, 4/4.5, 6.8/4, 6/4.5, 0.8/3, 2/3.5, 4.8/3, 6.8/3.5,
      0/2.5, 2.8/2, 4.8/2.5, 6.8/2, 0/1, 2/1, 4/1, 6/1, 0/0, 2/0, 4/0, 6/0} {\fill (\hx,\hy) circle (0.11);}
  % the undominated vertices
  \foreach \hx/\hy in {2.8/6.5, 6.8/6.5, 0.8/5.5, 4.8/5.5, 0.8/4.5, 2.8/4.5, 0.8/1.5, 2.8/1.5, 4.8/1.5, 6.8/1.5,
      0.8/0.5, 2.8/0.5, 4.8/0.5, 6.8/0.5} {\draw[thick,fill=white] (\hx-0.1,\hy-0.1) rectangle (\hx+0.1,\hy+0.1);}
  % the two pairs of rows that are not joined
  \draw[dashed] (-0.95,6.25) .. controls (-2.2,5.6) and (-2.2,2.9) .. (-0.95,2.25);
  \draw[dashed] (-0.95,5.25) .. controls (-1.6,4.8) and (-1.6,3.7) .. (-0.95,3.25);
  % right: one cell with names, and the table of D
  \begin{scope}[shift={(9.1,4.9)}]
    \draw[black!55] (0,0) rectangle (1.6,1);
    \foreach \hx/\hy in {0/0, 1.6/0, 0/1, 1.6/1} {\draw[fill=white] (\hx,\hy) circle (0.07);}
    \node[below] at (0,-0.05) {\small $X$};
    \node[below] at (1.6,-0.05) {\small $R$};
    \node[above] at (0,1.05) {\small $C$};
    \node[above] at (1.6,1.05) {\small $K$};
  \end{scope}
  \foreach \hy/\lab/\ca/\cb/\cc/\cd in {3.2/{}/0/1/2/3, 2.7/p/RC/\cdot/C/\cdot, 2.25/q/\cdot/RC/\cdot/C, 1.8/r/\cdot/\cdot/RC/RC,
      1.35/y/R/C/R/K, 0.9/z/C/R/K/R, 0.45/s/X/X/X/X, 0/t/X/X/X/X} {
    \node at (8.3,\hy) {\small $\lab$};
    \node at (9,\hy) {\small $\ca$};
    \node at (9.7,\hy) {\small $\cb$};
    \node at (10.4,\hy) {\small $\cc$};
    \node at (11.1,\hy) {\small $\cd$};
  }
  \draw (8.05,2.95) -- (11.45,2.95);
  \draw (8.58,3.4) -- (8.58,-0.2);
\end{tikzpicture}
\caption{The set $D$ in $G\car H$ (black), and its table. The squares are the undominated vertices. The edges between different
cells are not drawn. The vertices $X$ and $R$ are joined to the vertices with the same letter in the same column and another
row, except for the two pairs of rows with a dashed line. The vertices $X$ and $C$ are joined to those with the same letter in
the same row and a neighboring column, where the columns $3$ and $0$ are neighbors.}
\label{fig:ir}
\end{figure}

\begin{proof}
By Lemma~\ref{lem:corona} we have $\ir(G)=7$ and $\ir(H)=4$. Let $D$ be the set of $26$ vertices that is given by
Figure~\ref{fig:ir} and by the table in it. We show that $D$ is a maximal irredundant set.

\emph{Dominators.} Every $X(a,b)$ has the two dominators $X(s,b)$ and $X(t,b)$. The dominators of $K(a,b)$ are the vertices $R$,
$C$ and $K$ of its cell that are in $D$. Table~\ref{tab:dom} shows the dominators of the other vertices. For $R(a,b)$ it lists
all rows $c$ with $R(c,b)\in D$ and $c\simeq a$, and for $C(a,b)$ all columns $e$ with $C(a,e)\in D$ and $e\simeq b$. The letter
$X$ or $K$ in the table stands for the vertex $X(a,b)$ or $K(a,b)$ of the same cell. We see that only vertices $K$ are
undominated, namely those in the six empty cells and in the rows $s$ and $t$.

\begin{table}[ht]
\centering
\begin{tabular}{c|cccc@{\qquad\qquad}c|cccc}
$R$ & $0$ & $1$ & $2$ & $3$ & $C$ & $0$ & $1$ & $2$ & $3$\\
\hline
$p$ & $p,y$ & $q$ & $r,y$ & $r$ & $p$ & $0$ & $0,2$ & $2$ & $0,2$\\
$q$ & $p$ & $q,z$ & $r$ & $r,z$ & $q$ & $1,3$ & $1$ & $1,3$ & $3$\\
$r$ & $p,y$ & $q,z$ & $r,y$ & $r,z$ & $r$ & $3$ & $2$ & $2,3$ & $2,3$\\
$y$ & $p,y$ & $z$ & $r,y$ & $r,z,K$ & $y$ & $1$ & $1$ & $1$ & $K$\\
$z$ & $y$ & $q,z$ & $r,y,K$ & $r,z$ & $z$ & $0$ & $0$ & $K$ & $0$\\
$s$, $t$ & $p,y,X$ & $q,z,X$ & $r,y,X$ & $r,z,X$ & $s$, $t$ & $X$ & $X$ & $X$ & $X$
\end{tabular}
\caption{The dominators of $R(a,b)$ and of $C(a,b)$ in the proof of Theorem~\ref{thm:ir}.}
\label{tab:dom}
\end{table}

\emph{Private neighbors.} The places in Table~\ref{tab:dom} with a single entry belong to private neighbors. In a cell with the
entry $RC$ the vertex $K$ has two dominators, and in the rows $s$ and $t$ it has none. So
\begin{gather*}
  \pn(R(p,0))=\{R(q,0)\},\quad\pn(R(q,1))=\{R(p,1)\},\quad\pn(R(r,2))=\{R(q,2)\},\\
  \pn(R(r,3))=\{R(p,3)\},\quad\pn(C(p,0))=\{C(p,0)\},\quad\pn(C(q,1))=\{C(q,1)\},\\
  \pn(C(r,2))=\{C(r,1)\},\quad\pn(C(r,3))=\{C(r,0)\},\quad\pn(X(a,b))=\{C(a,b)\}
\end{gather*}
for $a\in\{s,t\}$ and all $b$. The other ten elements of $D$ are $C(p,2)$, $C(q,3)$ and the eight in the rows $y$ and $z$. Each
of them is the only element of $D$ in its cell and has the vertex $K$ of this cell as a private neighbor. So $D$ is irredundant.

\emph{$D$ is maximal.} We use Lemma~\ref{lem:kill}. The vertices $v\notin D$ for which $N[v]$ contains an undominated vertex are
the vertices $K$, $R$ and $C$ of the empty cells and of the cells in the rows $s$ and $t$. All of them kill an element of $D$:
\[
\begin{array}{c|cccccc|c}
 & (p,1) & (p,3) & (q,0) & (q,2) & (r,0) & (r,1) & (a,b),\ a\in\{s,t\}\\
\hline
K & R(q,1) & R(r,3) & R(p,0) & R(r,2) & C(r,3) & C(r,2) & X(a,b)\\
R & R(q,1) & R(r,3) & R(p,0) & R(r,2) & R(p,0) & R(q,1) & R(p,0),R(q,1),R(r,2),R(r,3)\\
C & C(p,0) & C(p,0) & C(q,1) & C(q,1) & C(r,3) & C(r,2) & X(a,b)
\end{array}
\]
In the last column the four entries for $R(a,b)$ belong to $b=0,1,2,3$. To check an entry one looks at the private neighbors
above. For example, $R(p,1)$ is the only private neighbor of $R(q,1)$, and it is equal or adjacent to $K(p,1)$, $R(p,1)$ and
$R(r,1)$. The vertex $C(p,0)$ is adjacent to $C(p,1)$ and $C(p,3)$, and the vertices $R(s,b)$ and $R(t,b)$ are adjacent to all
other vertices $R$ in the column $b$.
\end{proof}

In this example $\gamma(G\car H)\ge28$, because the closed neighborhoods of the $7$ leaves of $G$ are disjoint. Jacobson and
Kinch \cite{JK} proved that $\gamma(G\car H)\ge n\gamma(H)$ if $G$ has $n$ vertices with pairwise disjoint closed neighborhoods.

\subsection{How small can the quotient be?}

\begin{theorem}\label{thm:family}
\begin{enumerate}
\item[(a)] If $G$ and $H$ are coronas, then $\ir(G\car H)\ge\frac23\ir(G)\ir(H)$.
\item[(b)] For every $k\ge1$ there are coronas $G$ and $H$ with $4k+8$ and $12$ vertices such that $\ir(G)\ir(H)=12k+24$ and
$\ir(G\car H)\le8k+28$. So the constant $\frac23$ in \textup{(a)} is the best possible one.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (a)]
Let $G$ and $H$ be the coronas of graphs with $n$ and $m$ vertices. By Lemma~\ref{lem:corona} we have $\ir(G)\ir(H)=nm$, which
is the number of cells. Let $D$ be a maximal irredundant set of $G\car H$, let $E$ be the number of cells without elements of
$D$, and $T$ the number of cells with at least two.

Let the cell $(a,b)$ be empty. Then $K(a,b)$ is undominated, and by Lemma~\ref{lem:kill} it kills some $d\in D$. So
$\pn(d)\subseteq\{R(a,b),C(a,b)\}$. The element $d$ is not in the cell $(a,b)$. So it cannot be adjacent to both of these
vertices. Hence $\pn(d)=\{R(a,b)\}$ and $d=R(c,b)$ for some $c$, or $\pn(d)=\{C(a,b)\}$ and $d=C(a,e)$ for some $e$. In the
first case $K(c,b)$ is adjacent to $d$, but is not a private neighbor of $d$. So the cell $(c,b)$ contains another element of
$D$. In the second case the same is true for the cell $(a,e)$. We choose one such $d$ for every empty cell. Different empty
cells have different $d$, because $\pn(d)$ determines the cell. Every $d$ is a vertex $R$ or $C$ in a cell with at least two
elements of $D$. So $E\le2T$.

It follows that $|D|\ge(nm-E-T)+2T=nm-E+T\ge nm-\frac12E$. Moreover $nm\ge E+T\ge\frac32E$. So $|D|\ge nm-\frac13nm=\frac23nm$.
\end{proof}

\begin{proof}[Proof of (b)]
Let $A$ consist of two complete graphs with the vertices $u_1,\dots,u_k,y$ and $v_1,\dots,v_k,z$, of the edges $u_iv_i$ for
$i=1,\dots,k$, and of two more vertices $s$ and $t$ that are adjacent to each other and to all other vertices. Let $B$ be the
$6$-cycle with the vertices $0,1,\dots,5$ in this order. Let $G$ and $H$ be the coronas of $A$ and $B$. By
Lemma~\ref{lem:corona} we have $\ir(G)\ir(H)=(2k+4)\cdot6$. Let $D$ be the set
\[
\begin{array}{c|cccccc}
 & 0 & 1 & 2 & 3 & 4 & 5\\
\hline
u_i & RC & \cdot & \cdot & \cdot & \cdot & RC\\
v_i & \cdot & \cdot & RC & RC & \cdot & \cdot\\
y & R & RC & K & K & RC & R\\
z & K & RC & R & R & RC & K\\
s,\,t & X & X & X & X & X & X
\end{array}
\]
with $4k+4k+8+8+12=8k+28$ elements. We show that it is a maximal irredundant set.

As before, every $X(a,b)$ has the dominators $X(s,b)$ and $X(t,b)$, and the dominators of $K(a,b)$ are in its cell.
Table~\ref{tab:dom2} shows the dominators of the vertices $R$ and $C$ in the same way as Table~\ref{tab:dom}. There $u_*$ stands
for all of $u_1,\dots,u_k$, and $v_*$ for all of $v_1,\dots,v_k$. The undominated vertices are the vertices $K$ in the empty
cells and in the rows $s$ and $t$, and the vertices $C(u_i,2)$, $C(u_i,3)$, $C(v_i,0)$ and $C(v_i,5)$.

\begin{table}[ht]
\centering
\begin{tabular}{c|cccccc}
$R$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$\\
\hline
$u_i$ & $u_*,y$ & $y$ & $v_i$ & $v_i$ & $y$ & $u_*,y$\\
$v_i$ & $u_i$ & $z$ & $v_*,z$ & $v_*,z$ & $z$ & $u_i$\\
$y$ & $u_*,y$ & $y$ & $K$ & $K$ & $y$ & $u_*,y$\\
$z$ & $K$ & $z$ & $v_*,z$ & $v_*,z$ & $z$ & $K$\\
$s$, $t$ & $u_*,y,X$ & $y,z,X$ & $v_*,z,X$ & $v_*,z,X$ & $y,z,X$ & $u_*,y,X$
\end{tabular}

\medskip
\begin{tabular}{c|cccccc}
$C$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$\\
\hline
$u_i$ & $0,5$ & $0$ & none & none & $5$ & $0,5$\\
$v_i$ & none & $2$ & $2,3$ & $2,3$ & $3$ & none\\
$y$ & $1$ & $1$ & $1,K$ & $4,K$ & $4$ & $4$\\
$z$ & $1,K$ & $1$ & $1$ & $4$ & $4$ & $4,K$\\
$s$, $t$ & $X$ & $X$ & $X$ & $X$ & $X$ & $X$
\end{tabular}
\caption{The dominators of $R(a,b)$ and of $C(a,b)$ in the proof of Theorem~\ref{thm:family}(b).}
\label{tab:dom2}
\end{table}

The places with one entry give the private neighbors:
\begin{gather*}
  \pn(R(u_i,b))=\{R(v_i,b)\}\ (b=0,5),\qquad\pn(R(v_i,b))=\{R(u_i,b)\}\ (b=2,3),\\
  \pn(C(u_i,0))=\{C(u_i,1)\},\qquad\pn(C(u_i,5))=\{C(u_i,4)\},\\
  \pn(C(v_i,2))=\{C(v_i,1)\},\qquad\pn(C(v_i,3))=\{C(v_i,4)\},\\
  \pn(R(y,b))=\{R(y,b),R(u_1,b),\dots,R(u_k,b)\}\ (b=1,4),\\
  \pn(R(z,b))=\{R(z,b),R(v_1,b),\dots,R(v_k,b)\}\ (b=1,4),
\end{gather*}
and $\pn(X(a,b))=\{C(a,b)\}$ for $a\in\{s,t\}$ and all $b$. The vertices $C(y,b)$ and $C(z,b)$ with $b=1,4$ are their own
private neighbors. The other elements of $D$ are $R(y,0)$, $R(y,5)$, $K(y,2)$, $K(y,3)$, $K(z,0)$, $K(z,5)$, $R(z,2)$ and
$R(z,3)$. They are alone in their cells, and the vertex $K$ of the cell is a private neighbor. So $D$ is irredundant.

For the maximality we use Lemma~\ref{lem:kill}. In the rows $u_i$ the vertices $v\notin D$ for which $N[v]$ contains an
undominated vertex are the vertices $K$, $R$ and $C$ in the columns $1$ to $4$, and $X(u_i,2)$ and $X(u_i,3)$. Every one of them
kills an element of $D$:
\begin{itemize}
\item $K(u_i,1)$, $C(u_i,1)$ and $C(u_i,2)$ kill $C(u_i,0)$, and $K(u_i,4)$, $C(u_i,4)$ and $C(u_i,3)$ kill $C(u_i,5)$.
\item $K(u_i,b)$, $R(u_i,b)$ and $X(u_i,b)$ kill $R(v_i,b)$ for $b=2,3$.
\item $R(u_i,b)$ kills $R(y,b)$ for $b=1,4$, because $u_1,\dots,u_k,y$ are pairwise adjacent.
\end{itemize}
The rows $v_i$ follow by symmetry. The permutation that exchanges $u_i$ with $v_i$ for all $i$ and $y$ with $z$ is an
automorphism of $A$, the map $b\mapsto2-b$ modulo $6$ is an automorphism of $B$, and together they map $D$ to itself. Now let
$a\in\{s,t\}$. The vertices $K(a,b)$ and $C(a,b)$ kill $X(a,b)$. The vertex $R(a,b)$ is adjacent to all other vertices $R$ in
the column $b$. So it kills $R(u_1,b)$ for $b=0,5$, it kills $R(y,b)$ for $b=1,4$, and it kills $R(v_1,b)$ for $b=2,3$. This
proves that $D$ is maximal, so $\ir(G\car H)\le8k+28$. The quotient $(8k+28)/(12k+24)$ tends to $\frac23$.
\end{proof}

\begin{remark}\label{rem:all}
For all graphs we have $\gamma(G)\le2\ir(G)-1$ by theorems of Allan and Laskar \cite{AL} and of Bollob\'as and Cockayne
\cite{BC}. With the theorem of Clark and Suen \cite{CS} this gives
\[
  \ir(G\car H)>\tfrac12\gamma(G\car H)\ge\tfrac14\gamma(G)\gamma(H)\ge\tfrac14\ir(G)\ir(H).
\]
With the bound in the preprint \cite{AK} the constant $\frac14$ becomes $\frac13$.
\end{remark}

\section{Small counterexamples}\label{sec:small}

Here $nK_r$ is the disjoint union of $n$ complete graphs with $r$ vertices, and $K_4-e$ is $K_4$ without one edge.

\begin{proposition}\label{prop:small}
\begin{enumerate}
\item[(a)] $\Gamma(G\coc H)=\Gamma(G\cod H)=2<\Gamma(G)\Gamma(H)=4$ for $G=H=2K_1$.
\item[(b)] $\psi(G\sym H)=\psi(G\dis H)=4>\psi(G)\psi(H)=2$ for $G=2K_1$ and $H=2K_2$.
\item[(c)] $\ad(G\cod H)\le3<\ad(G)\ad(H)=4$ for $G=H=3K_2$.
\item[(d)] $\ad(H\lex G)=\ad(G\sym H)=\ad(G\dis H)=3>\ad(G)\ad(H)=2$ for $G=3K_1$ and $H=K_4-e$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We have $\Gamma(2K_1)=2$. The product $2K_1\coc2K_1$ is $2K_2$, and $2K_1\cod2K_1$ is a $4$-cycle. In both graphs every
minimal dominating set has two elements.

(b) Clearly $\psi(2K_1)=1$. In $2K_2$ there are only two edges, so three classes cannot be pairwise joined, and $\psi(2K_2)=2$.
Since $G$ has no edges, two vertices of $G\sym H$ or of $G\dis H$ are adjacent if and only if their second coordinates are
adjacent. So both products consist of two disjoint $4$-cycles. Let $p_1,p_2$ and $r_1,r_2$ be the two pairs of opposite vertices
of the first one, and $s_1,s_2$ and $u_1,u_2$ those of the second one. The sets $\{p_1,s_1\}$, $\{r_1,s_2\}$, $\{p_2,u_1\}$ and
$\{r_2,u_2\}$ are independent, and every two of them are joined by an edge. The six edges are $p_1r_1$, $s_1u_1$, $p_1r_2$,
$r_1p_2$, $s_2u_2$ and $p_2r_2$. So the achromatic number is at least $4$. It is not larger, because five classes would need ten
edges, and there are only eight.

(c) By Corollary~\ref{cor:thin}(a) we have $\ad(3K_2)=2$. Let $e_1,e_2,e_3$ be the edges of $G$ and $f_1,f_2,f_3$ those of $H$.
Let $z_i=(a_i,x_i)$ with $a_i\in e_i$ and $x_i\in f_i$ for $i=1,2,3$. A vertex $(b,y)$ with $b\in e_r$ and $y\in f_c$ lies in
$N[z_i]$ only if $i=r$ or $i=c$, because otherwise $b\perp a_i$ and $y\perp x_i$. So no vertex lies in all three sets $N[z_i]$,
and Theorem~\ref{thm:thin} gives $\ad(G\cod H)\le3$.

(d) We have $\ad(3K_1)=1$. Let $c_1$ and $c_2$ be the two vertices of degree $3$ in $K_4-e$, and $e_1$ and $e_2$ the other two.
The sets $\{c_1,e_1\}$ and $\{c_2,e_2\}$ are dominating. They are indivisible, because $\{e_1\}$ and $\{e_2\}$ are not
dominating. With Lemma~\ref{lem:one} we get $\ad(K_4-e)=2$.

Since $G$ has no edges, two vertices of $H\lex G$, of $G\sym H$ or of $G\dis H$ are adjacent if and only if their coordinates in
$H$ are adjacent. So each of these graphs is the complete $3$-partite graph $P$ with parts of $3$, $3$ and $6$ vertices. Three
vertices from different parts have no other common closed neighbor than themselves, so $\ad(P)\le3$ by Theorem~\ref{thm:thin}.
By Lemma~\ref{lem:one} we have $\ad(P)\ge2$. Suppose that there is a partition of $V(P)$ into two indivisible dominating sets
$S$ and $S'$, and let $|S|\ge6$. Two adjacent vertices of $P$ form a dominating set. So neither $S$ nor $S'$ contains two
disjoint edges. Hence all vertices of $S$ except at most one are in the same part. This has to be the part with $6$ vertices,
and at least $5$ of them are in $S$. So $S$ contains at most one vertex of the other two parts, and $S'$ contains at least $5$
of their $6$ vertices. But then $S'$ contains two disjoint edges, a contradiction.
\end{proof}

The complement of $3K_2\cod3K_2$ in part (c) is the direct product of two octahedra $K_{2,2,2}$. Its domination number is $3$,
and in \cite{NR} it is the counterexample to $\gamma(G\times H)\ge\gamma(G)\gamma(H)$. So part (c) also follows from
Corollary~\ref{cor:thin}(b).

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python and need no other packages. No computation is
used in the proofs.

The program \file{verify.py} works from the definitions. For all $153$ pairs of graphs with $2$, $3$ or $4$ vertices it tests
the inequalities of the $22$ entries, by complete enumeration of the vertex sets of the products. For $\psi$ it looks for
complete colorings and checks them. No entry that is marked as true in Table~\ref{tab:results} fails, and neither does Vizing's
conjecture. Then it checks the counterexamples of this paper, the sets in Theorem~\ref{thm:family}(b) for $k\le6$, and the
example of Kuenzel and Rall for item 2. For Corollary~\ref{cor:eqv} it checks Lemma~\ref{lem:light} by a list of all $79560$
nonempty independent sets $C\subseteq Q$ with $w(C)<1$. To make sure that the definitions are the same as in \cite{NR}, it also
computes $45$ numbers that are printed there. One of them comes out differently: for the disjoint union $G_2$ of $K_2$ and $K_1$
we find $\ad(G_2\cod G_2)=3$, where \cite[page 67]{NR} has $2$. The entry in the table there is not affected.

The program \file{second\_check.py} shares no code with the first one. It tests the entries that are true or open for the same
pairs of graphs with search trees. It carries out the exchanges in the proof of Theorem~\ref{thm:thin} for the products in
Section~\ref{sec:ad}, compares Theorem~\ref{thm:grid} with exact covers and Lemma~\ref{lem:root} with exact fractional chromatic
numbers, checks Lemma~\ref{lem:light} for the graphs in Remark~\ref{rem:eqv} and for smaller ones, takes random irredundant sets
apart as in Section~\ref{sec:dis}, and compares Tables~\ref{tab:dom} and~\ref{tab:dom2} and the lists in Section~\ref{sec:ir}
with the definitions.

\section{Open questions}\label{sec:open}

Of the $22$ entries only Vizing's conjecture is left. Some of the answers lead to new questions.

\begin{question}\label{q:psi}
How few vertices can two graphs $G$ and $H$ with $\psi(G\eqv H)<\psi(G)\,\psi(H)$ have? The graphs in Remark~\ref{rem:eqv} have
$31+33=64$ vertices. If both graphs have at most $5$ vertices, then our second program finds a complete coloring of $G\eqv H$
with at least $\psi(G)\,\psi(H)$ classes. And how small can the quotient $\psi(G\eqv H)/(\psi(G)\,\psi(H))$ be? In our examples
it is close to $1$.
\end{question}

\begin{question}
What is the infimum of $\ir(G\car H)/(\ir(G)\ir(H))$ over all graphs $G$ and $H$? By Remark~\ref{rem:all} and
Theorem~\ref{thm:family} it lies between $\frac14$ and $\frac23$.
\end{question}

\begin{question}
What is the smallest constant $c$ such that $\ad(G\times H)\le c\min\{\ad(G),\ad(H)\}$ for all graphs $G$ and $H$? By
Proposition~\ref{prop:direct} we have $c\le3$. Our first program finds $\ad(G\times H)=3$ for $G=K_4-e$ and $H=K_4$. Since
$\ad(K_4-e)=2$, this gives $c\ge\frac32$.
\end{question}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{AK}
M. Aliabadi and E. Krop, A $2/3$ bound for Vizing's conjecture, preprint, version 3, 9 September 2026.
\href{https://arxiv.org/abs/2607.01109v3}{arXiv:2607.01109v3}.

\bibitem{AL}
R. B. Allan and R. Laskar, On domination and independent domination numbers of a graph, \emph{Discrete Math.} \textbf{23} (1978),
73-76. \href{https://doi.org/10.1016/0012-365X(78)90105-X}{doi:10.1016/0012-365X(78)90105-X}.

\bibitem{BG}
A. M. Barcalkin and L. F. German, The external stability number of the Cartesian product of graphs, \emph{Bul. Akad. Stiinte RSS
Moldoven.} \textbf{94} (1979), no.~1, 5-8 (in Russian).

\bibitem{BC}
B. Bollob\'as and E. J. Cockayne, Graph-theoretic parameters concerning domination, independence, and irredundance, \emph{J. Graph
Theory} \textbf{3} (1979), 241-249. \href{https://doi.org/10.1002/jgt.3190030306}{doi:10.1002/jgt.3190030306}.

\bibitem{B}
B. Bre\v{s}ar, Vizing-like conjecture for the upper domination of Cartesian products of graphs - the proof, \emph{Electron. J.
Combin.} \textbf{12} (2005), Note 12. \href{https://doi.org/10.37236/1979}{doi:10.37236/1979}.

\bibitem{BDG}
B. Bre\v{s}ar, P. Dorbec, W. Goddard, B. L. Hartnell, M. A. Henning, S. Klav\v{z}ar, and D. F. Rall, Vizing's conjecture: a survey
and recent results, \emph{J. Graph Theory} \textbf{69} (2012), 46-76.
\href{https://doi.org/10.1002/jgt.20565}{doi:10.1002/jgt.20565}.

\bibitem{BKR}
B. Bre\v{s}ar, S. Klav\v{z}ar, and D. F. Rall, Dominating direct products of graphs, \emph{Discrete Math.} \textbf{307} (2007),
1636-1642. \href{https://doi.org/10.1016/j.disc.2006.09.013}{doi:10.1016/j.disc.2006.09.013}.

\bibitem{CS}
W. E. Clark and S. Suen, An inequality related to Vizing's conjecture, \emph{Electron. J. Combin.} \textbf{7} (2000), Note 4.
\href{https://doi.org/10.37236/1542}{doi:10.37236/1542}.

\bibitem{CH}
E. J. Cockayne and S. T. Hedetniemi, Towards a theory of domination in graphs, \emph{Networks} \textbf{7} (1977), 247-261.
\href{https://doi.org/10.1002/net.3230070305}{doi:10.1002/net.3230070305}.

\bibitem{CHM}
E. J. Cockayne, S. T. Hedetniemi, and D. J. Miller, Properties of hereditary hypergraphs and middle graphs, \emph{Canad. Math.
Bull.} \textbf{21} (1978), 461-468. \href{https://doi.org/10.4153/CMB-1978-079-5}{doi:10.4153/CMB-1978-079-5}.

\bibitem{II}
W. Imrich and H. Izbicki, Associative products of graphs, \emph{Monatsh. Math.} \textbf{80} (1975), 277-281.
\href{https://doi.org/10.1007/BF01472575}{doi:10.1007/BF01472575}.

\bibitem{JK}
M. S. Jacobson and L. F. Kinch, On the domination of the products of graphs II: trees, \emph{J. Graph Theory} \textbf{10} (1986),
97-106. \href{https://doi.org/10.1002/jgt.3190100112}{doi:10.1002/jgt.3190100112}.

\bibitem{KR}
K. Kuenzel and D. F. Rall, On independent domination in direct products, \emph{Graphs Combin.} \textbf{39} (2023), no.~1, Paper
No.~7. \href{https://arxiv.org/abs/2203.12397}{arXiv:2203.12397}.

\bibitem{Lratio}
L. Lov\'asz, On the ratio of optimal integral and fractional covers, \emph{Discrete Math.} \textbf{13} (1975), 383-390.
\href{https://doi.org/10.1016/0012-365X(75)90058-8}{doi:10.1016/0012-365X(75)90058-8}.

\bibitem{Lbook}
L. Lov\'asz, \emph{Combinatorial Problems and Exercises}, 2nd ed., North-Holland, Amsterdam, 1993.

\bibitem{NR}
R. J. Nowakowski and D. F. Rall, Associative graph products and their independence, domination and coloring numbers, \emph{Discuss.
Math. Graph Theory} \textbf{16} (1996), 53-79. \href{https://doi.org/10.7151/dmgt.1023}{doi:10.7151/dmgt.1023}.

\bibitem{V}
V. G. Vizing, Some unsolved problems in graph theory, \emph{Uspekhi Mat. Nauk} \textbf{23} (1968), no.~6, 117-134 (in Russian).

\bibitem{Z}
B. Zelinka, Adomatic and idomatic numbers of graphs, \emph{Math. Slovaca} \textbf{33} (1983), 99-103.
\href{http://dml.cz/dmlcz/130402}{dml.cz/dmlcz/130402}.

\end{thebibliography}
\end{document}